\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns,backgrounds}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{okgreen}{RGB}{27,120,55}
\definecolor{okgreenfill}{RGB}{236,249,233}
\definecolor{newgreen}{RGB}{12,92,40}
\definecolor{newgreenfill}{RGB}{152,218,164}
\definecolor{failred}{RGB}{165,20,35}
\definecolor{failredfill}{RGB}{235,162,162}
\definecolor{opengrey}{RGB}{95,95,100}
\definecolor{opengreyfill}{RGB}{212,212,216}
\definecolor{accentblue}{RGB}{30,90,160}
\definecolor{accentbluefill}{RGB}{196,218,242}
\definecolor{accentamber}{RGB}{180,105,15}
\definecolor{accentamberfill}{RGB}{254,240,210}
\definecolor{accentpurple}{RGB}{95,40,140}
\definecolor{accentpurplefill}{RGB}{195,174,224}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=linkblue,
  pdftitle={Proof-Hierarchy Separations, Width Lifting, and Integer Coefficient Cliffs},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\figonecaption}{\textbf{Before-and-after overview across three panels covering our four main result clusters.}}

\title{\Large\bfseries Proof-Hierarchy Separations, Width Lifting, and Integer Coefficient Cliffs}
\author{Dave Goel}
\date{\small First version: December 2, 2026. This version (2.07): December 5, 2026.}

\begin{document}
\maketitle

\begin{abstract}
Comparing geometric cutting-plane and branch-and-cut proof systems against algebraic and linear-equation proof systems is a central theme of propositional proof complexity and discrete optimization. We resolve four structural boundaries across these hierarchies.\footnote{Expanded version, with further results \cite{Goel2026P4bExpanded}: \url{https://hexagonmath.org/2612.00196}}

First, refining Hirsch and Kojevnikov's width-$4$ unary (small-coefficient) refutation of undirected mod-$2$ Tseitin formulas, we construct explicit $O_p(n^2)$-line unary refutations of directed mod-$p$ Tseitin formulas for every integer modulus $p \ge 2$ in width-$3$ Resolution over Cutting Planes (and width-$2$ with split-case elimination). We also give polynomial-size compilers from integer Resolution over linear equations with no variable-coefficient growth, and from binary-encoded Split Cuts, Cross Cuts, and $k$-Simplicial Cuts with zero multiplier-magnitude blowup into bounded-width Resolution over Cutting Planes. Second, upgrading the logarithmic-degree lifted flow separation of G\"o\"os, Kamath, Robere, and Sokolov and Garg et al., we give a self-contained degree-$6$ residual-cut width proof and explicit \emph{polynomial monomial-size} twin-free Nullstellensatz ($\mathrm{NS}/\F$) and Polynomial Calculus with Resolution ($\mathrm{PCR}/\F$) refutations over \emph{every} field $\F$. Combined with the functional pigeonhole principle, this establishes bidirectional exponential/superpolynomial incomparability against semantic Cutting Planes, Split Cuts, and unary Stabbing Planes.

Third, we prove a universal width-lifting theorem for arbitrary-size DAG-like semantic Resolution over linear equations working uniformly across every field characteristic (including characteristic zero, where Polynomial Calculus degree reductions do not apply), yielding explicit Boolean CNF separations from unary Cutting Planes, algebraic systems, and distinct prime moduli. Fourth, we isolate an exact Boolean Lebesgue-measure barrier on positive-dimensional $0$--$1$ polytopes and construct explicit full-dimensional integer-coefficient Eisenstein polytopes in every fixed dimension $d \ge 2$ that admit $1$-round binary-encoded refutations yet force exponentially many bounded-coefficient steps (for fixed $k$ in the large-length separation regime) even in real-semantic Resolution over Sum-of-Squares and $k$-branch Cross Cuts, alongside tight logarithmic Stabbing Planes depth versus polynomial Chv\'atal--Gomory and Split Cut rank. These results are verified in Lean.\footnote{The formal statements of Theorems~2.1 and~2.2, Lemma~3.1, and Theorems~3.2 and~4.1 are proved in Lean~4 for inputs satisfying the stated hypotheses, from Lean's three standard axioms and, for the bidirectional separation corollary of Theorem~2.2(c), the published lifting, simulation, and boundary-expander lower-bound theorems~\cite{AR01,FGI+21,GGKS18,IPS99,MN15}, checked with lake comparator using nanoda 0.4.32, and registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000103&version=1} with Lean source at \url{https://github.com/david44hello/paper_proof-hierarchy-separations/tree/v2.01/lean}}
\end{abstract}

\begin{figure}[p]
\centering
\resizebox{0.90\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  panel/.style={draw=black!35, rounded corners=5pt, fill=white, inner sep=0pt},
  hdr/.style={font=\small\bfseries, anchor=west},
  subhdr/.style={font=\scriptsize\bfseries, anchor=west},
  priorok/.style={draw=okgreen!75, thick, fill=okgreenfill, rounded corners=2pt, align=center, font=\scriptsize, inner sep=2.5pt},
  newok/.style={draw=newgreen, very thick, fill=newgreenfill, postaction={pattern=north east lines, pattern color=newgreen!25}, rounded corners=2pt, align=center, font=\scriptsize, inner sep=2.5pt},
  openbox/.style={draw=opengrey, dashed, thick, fill=opengreyfill, rounded corners=2pt, align=center, font=\scriptsize, text=black!80, inner sep=2.5pt},
  barrier/.style={draw=failred, very thick, double=white, double distance=0.7pt, fill=failredfill, rounded corners=2.5pt, align=center, font=\scriptsize\bfseries, text=failred!55!black, inner sep=3pt},
  arr/.style={-{Stealth[length=2.8mm]}, very thick, accentblue},
  sepa/.style={{Stealth[length=2.0mm]}-{Stealth[length=2.0mm]}, very thick, failred!85!black, dashed}
]

\node[priorok, minimum height=0.46cm, inner xsep=8pt] at (2.8, 22.35) {\textbf{Proved (prior)}};
\node[openbox, minimum height=0.46cm, inner xsep=8pt] at (7.5, 22.35) {\textbf{Open / limited} (\textbf{?})};
\node[newok, minimum height=0.46cm, inner xsep=8pt] at (12.2, 22.35) {\textbf{NEW (this paper)}};
\node[barrier, minimum height=0.46cm, inner xsep=8pt] at (16.9, 22.35) {\textbf{Barrier / $\perp_{\exp}$}};

\draw[panel] (0.0, 14.55) rectangle (19.6, 21.85);
\node[hdr] at (0.35, 21.40) {(a) Unary $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_p$ \& All-Field $\mathrm{NS}/\F,\mathrm{PCR}/\F$ vs.\ $\mathrm{CP}/\mathrm{SC}/\mathrm{SP}^*$ (Thms.~\ref{thm:rescp-tseitin}--\ref{thm:flow-lifting})};

\node[subhdr, text=black!75] at (0.35, 20.80) {BEFORE (Prior work~\cite{GHP02,HK06,RT08,GGKS18,GKRS19})};
\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 20.32) {1.\ Unary $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_p$:};
\node[font=\scriptsize, text=black!70] at (3.25, 19.90) {$p{=}2$ undir.};
\node[font=\scriptsize, text=black!70] at (5.50, 19.90) {$p{=}2$ dir.};
\node[font=\scriptsize, text=black!70] at (7.75, 19.90) {all $p{\ge}3$ dir.};
\node[font=\scriptsize\bfseries, anchor=east] at (2.10, 19.30) {$w{=}4$};
\node[font=\scriptsize\bfseries, anchor=east] at (2.10, 18.42) {$w{=}3$, $2{+}\mathrm{SC}^*$};
\node[priorok, minimum width=2.05cm, minimum height=0.70cm] at (3.25, 19.30) {\textbf{Proved}~\cite{HK06}\\$O(n^2)$};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (5.50, 19.30) {\textbf{?}};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (7.75, 19.30) {\textbf{?}};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (3.25, 18.42) {\textbf{?}};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (5.50, 18.42) {\textbf{?}};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (7.75, 18.42) {\textbf{?}};

\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 17.64) {2.\ Flow separation \& cut compilers:};
\node[openbox, text width=2.45cm, align=center, minimum height=0.80cm, anchor=west] (bAlg) at (0.35, 16.86) {$\mathrm{NS}/\F,\mathrm{PCR}/\F$\\deg $O(\log n)$~\cite{GKRS19}};
\node[openbox, text width=2.45cm, align=center, minimum height=0.80cm, anchor=east] (bGeo) at (8.95, 16.86) {$\mathrm{CP},\mathrm{SC},\mathrm{SP}^*$\\$G$-FPHP vs.\ Flow};
\draw[opengrey, thick, dashed, <->] (bAlg.east) -- node[above, font=\scriptsize, text=black!75] {quasipoly \textbf{?}} (bGeo.west);
\node[priorok, text width=3.55cm, align=center, minimum height=0.56cm, anchor=west] at (0.35, 15.86) {$R(\mathrm{lin}) \ge_p R(\mathrm{CP}^*)$~\cite{RT08}};
\node[openbox, text width=4.55cm, align=center, minimum height=0.56cm, anchor=east] at (8.95, 15.86) {converse \& $\mathrm{SC}/\mathrm{Cross}$ compilers \textbf{?}};

\draw[arr] (9.20, 18.0) -- (10.10, 18.0);

\node[subhdr, text=okgreen!80!black] at (10.35, 20.80) {AFTER (Thms.~\ref{thm:rescp-tseitin} \&~\ref{thm:flow-lifting})};
\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 20.32) {1.\ Unary $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_p$ ($O_p(n^2)$, DP coeff $\le 1$):};
\node[font=\scriptsize, text=black!70] at (13.35, 19.90) {$p{=}2$ undir.};
\node[font=\scriptsize, text=black!70] at (15.65, 19.90) {$p{=}2$ dir.};
\node[font=\scriptsize, text=black!70] at (17.95, 19.90) {all $p{\ge}3$ dir.};
\node[font=\scriptsize\bfseries, anchor=east] at (12.18, 19.30) {$w{=}4$};
\node[font=\scriptsize\bfseries, anchor=east] at (12.18, 18.42) {$w{=}3$, $2{+}\mathrm{SC}^*$};
\node[priorok, minimum width=2.05cm, minimum height=0.70cm] at (13.35, 19.30) {\textbf{Proved}~\cite{HK06}\\$O(n^2)$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (15.65, 19.30) {\textbf{NEW}\\$O(n^2)$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (17.95, 19.30) {\textbf{NEW}\\$O_p(n^2)$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (13.35, 18.42) {\textbf{NEW}\\$O(n^2)$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (15.65, 18.42) {\textbf{NEW}\\$0$-$\mathrm{DIV}$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (17.95, 18.42) {\textbf{NEW}\\$O_p(n^2)$};

\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 17.64) {2.\ All-field poly size \& bounded-blowup compilers:};
\node[newok, text width=2.55cm, align=center, minimum height=0.80cm, anchor=west] (aAlg) at (10.35, 16.86) {\textbf{NEW} poly $\forall\F$\\deg-$6$ $\mathrm{NS}/\mathrm{PCR}$};
\node[newok, text width=2.55cm, align=center, minimum height=0.80cm, anchor=east] (aGeo) at (19.25, 16.86) {$\mathrm{CP},\mathrm{SC},\mathrm{SP}^*$\\$O(n)$ $G$-FPHP};
\draw[sepa] (aAlg.east) -- node[above, font=\scriptsize\bfseries, text=failred!75!black] {$\perp_{\exp}$ ($\forall\F$)} node[below, font=\scriptsize, text=failred!70!black] {$2^{\Omega(n)}$ / $2^{\Omega(\sqrt{n})}$} (aGeo.west);
\node[priorok, text width=3.15cm, align=center, minimum height=0.56cm, anchor=west] at (10.35, 15.86) {$R(\mathrm{lin}) \ge_p R(\mathrm{CP}^*)$~\cite{RT08}};
\node[newok, text width=5.20cm, align=center, minimum height=0.56cm, anchor=east] at (19.25, 15.86) {\textbf{NEW} compilers: $\mathrm{Res}(\mathrm{lin}_\Z),\mathrm{SC},\mathrm{Cross},\mathrm{Simp}_k$};

\node[barrier, text width=18.5cm, align=center, minimum height=0.46cm] at (9.80, 15.00) {$3$-$\mathrm{NF}$-$\mathrm{Res}(\mathrm{CP}^*)$ beats $\mathrm{Res},\mathrm{PCR}/\Q,\mathrm{PCR}/\F_q\,(q\text{ odd}),\mathrm{SoS}$ \quad\&\quad $\mathrm{NS}/\F,\mathrm{PCR}/\F \perp_{\exp} \mathrm{CP},\mathrm{SC},\mathrm{GMI},\mathrm{MIR},\mathrm{SP}^*$ ($\forall\F$)};

\draw[panel] (0.0, 7.65) rectangle (19.6, 14.15);
\node[hdr] at (0.35, 13.70) {(b) Field-Universal DAG Semantic Width Lifting for $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ (Lem.~\ref{lem:hall-chain} \& Thm.~\ref{thm:hall-width})};

\node[subhdr, text=black!75] at (0.35, 13.06) {BEFORE (Prior work~\cite{GK18,IS20,PT21,Part22,EGI25,dREGR26})};
\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 12.52) {DAG semantic width bounds by $\operatorname{char}(\F)$:};
\node[priorok, text width=1.45cm, align=center, minimum height=1.30cm, anchor=west] at (0.35, 11.48) {$\F_2$ ($p{=}2$)\\\textbf{Proved}\\\scriptsize\cite{GK18,IS20,EGI25}};
\node[openbox, text width=1.25cm, align=center, minimum height=1.30cm, anchor=west] at (2.05, 11.48) {$\F_3$\\($p{=}3$)\\\textbf{?}};
\node[openbox, text width=1.25cm, align=center, minimum height=1.30cm, anchor=west] at (3.55, 11.48) {$\F_5$\\($p{=}5$)\\\textbf{?}};
\node[openbox, text width=1.25cm, align=center, minimum height=1.30cm, anchor=west] at (5.05, 11.48) {$\cdots\;\F_p$\\(odd $p$)\\\textbf{?}};
\node[openbox, text width=2.20cm, align=center, minimum height=1.30cm, anchor=east] at (8.95, 11.48) {$\operatorname{char} 0$ ($\Q,\R,\C$)\\\textbf{?} ($\mathrm{PC}$ fails)};
\node[openbox, text width=8.42cm, align=center, minimum height=0.78cm, anchor=west] at (0.35, 9.84) {Prior non-$\F_2$ bounds: only non-CNF exp.-coeff.~\cite{PT21,Part22} or tree-like bounded-line~\cite{dREGR26}};

\draw[arr] (9.20, 10.95) -- (10.10, 10.95);

\node[subhdr, text=okgreen!80!black] at (10.35, 13.06) {AFTER (Lem.~\ref{lem:hall-chain} \& Thm.~\ref{thm:hall-width})};
\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 12.52) {Universal Hall-chain lifting (arbitrary DAGs, CNFs $F\circ G$):};
\node[priorok, text width=1.50cm, align=center, minimum height=1.30cm, anchor=west] at (10.35, 11.48) {$\F_2$ ($p{=}2$)\\\textbf{Proved}\\\scriptsize\cite{GK18,IS20,EGI25}};
\node[newok, text width=1.28cm, align=center, minimum height=1.30cm, anchor=west] at (12.10, 11.48) {$\F_3$\\($p{=}3$)\\\textbf{NEW}};
\node[newok, text width=1.28cm, align=center, minimum height=1.30cm, anchor=west] at (13.63, 11.48) {$\F_5$\\($p{=}5$)\\\textbf{NEW}};
\node[newok, text width=1.30cm, align=center, minimum height=1.30cm, anchor=west] at (15.16, 11.48) {$\cdots\;\F_p$\\(odd $p$)\\\textbf{NEW}};
\node[newok, text width=2.35cm, align=center, minimum height=1.30cm, anchor=east] at (19.25, 11.48) {$\operatorname{char} 0$ ($\Q,\R,\C$)\\\textbf{NEW} ($\Omega(\sqrt{D})$)};

\node[newok, text width=2.68cm, align=center, minimum height=0.78cm, anchor=west] at (10.35, 9.84) {$O(n)$ $\mathrm{CP}^*$\\$H$-$\mathrm{WPHP}\circ G_{10}$};
\node[newok, text width=2.76cm, align=center, minimum height=0.78cm] at (14.80, 9.84) {$O(n)$ lines $\mathrm{NS}/\mathrm{PCR}/\mathrm{SoS}$\\$\mathrm{Flow}_0\circ\mathrm{MAJ}_3$};
\node[newok, text width=2.68cm, align=center, minimum height=0.78cm, anchor=east] at (19.25, 9.84) {$O_p(n)$ $\mathrm{Res}(\mathrm{lin}_{\F_p})$\\vs.\ $\operatorname{char} 0$ \& $q{\neq}p$};

\node[barrier, text width=18.5cm, align=center, minimum height=0.54cm] at (9.80, 8.42) {Universal DAG semantic width barrier ($\forall \F$): \quad $w > \min\!\bigl(\operatorname{char}(\F) - 1,\;\sqrt{(D - rw_0)/(r + 1)}\bigr)$};

\draw[panel] (0.0, 0.25) rectangle (19.6, 7.25);
\node[hdr] at (0.35, 6.80) {(c) Full-Dimensional Integer Eisenstein Cliffs \& Exact Boolean Lebesgue-Measure Barrier (Thm.~\ref{thm:eisenstein})};

\node[subhdr, text=black!75] at (0.35, 6.18) {BEFORE (Prior work~\cite{Chv73,CKS90,HK06,DT20,BN26})};
\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 5.66) {1.\ Fixed dim.\ $d$ polytopes:};
\node[priorok, text width=2.45cm, align=center, minimum height=1.34cm, anchor=west] at (0.35, 4.70) {\textbf{Proved}~\cite{Chv73,CKS90,DT20}\\irrational slopes\\or small $d{=}2$};
\node[openbox, text width=2.75cm, align=center, minimum height=1.34cm, anchor=west] at (3.15, 4.70) {Integer $P_{\mathrm{int}}(d,K)$\\all $d \ge 2$:\\\textbf{?} ($1$ vs.\ $2^{\Omega(L_{\mathrm{LP}}/d)}$)};

\node[font=\scriptsize\bfseries, anchor=west] at (6.30, 5.66) {2.\ Boolean $[0,1]^N$:};
\begin{scope}[shift={(6.30, 4.00)}]
  \draw[opengrey, dashed, thick, fill=opengreyfill, rounded corners=2pt] (0,0) rectangle (2.65, 1.40);
  \node[font=\scriptsize\bfseries, text=black!80, align=center] at (1.325, 0.70) {$[0,1]^N$ volume\\obstruction \textbf{?}\\(open~\cite{HK06})};
\end{scope}
\node[priorok, text width=8.42cm, align=center, minimum height=0.72cm, anchor=west] at (0.35, 3.12) {Unrestricted binary split cuts: $\operatorname{poly}(L_{\mathrm{LP}})$ in fixed $d$~\cite{BN26}\\(matching $M$-bounded $\mathrm{SP}$ depth vs.\ $\mathrm{CG}/\mathrm{SC}$ rank open)};

\draw[arr] (9.20, 4.45) -- (10.10, 4.45);

\node[subhdr, text=okgreen!80!black] at (10.35, 6.18) {AFTER (Thm.~\ref{thm:eisenstein}(a,b))};
\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 5.66) {1.\ Integer Eisenstein $P_{\mathrm{int}}(d,K)$ ($\forall d{\ge}2$):};
\node[priorok, text width=1.80cm, align=center, minimum height=1.34cm, anchor=west] at (10.35, 4.70) {\textbf{Proved}\\irrational /\\small $d{=}2$};
\begin{scope}[shift={(12.43, 4.01)}]
  \draw[draw=newgreen, very thick, fill=newgreenfill, postaction={pattern=north east lines, pattern color=newgreen!25}, rounded corners=2pt] (0,0) rectangle (3.92, 1.38);
  \fill[white, rounded corners=1.2pt] (0.08, 0.08) rectangle (1.22, 1.30);
  \draw[okgreen!80!black, thick, fill=white] (0.22, 0.18) -- (0.88, 1.24) -- (1.07, 1.10) -- (0.41, 0.12) -- cycle;
  \draw[failred!80!black, thick] (0.13, 0.46) -- (1.16, 0.60);
  \draw[failred!80!black, thick] (0.17, 0.80) -- (1.18, 0.94);
  \node[font=\scriptsize, align=left, anchor=west] at (1.27, 0.69) {\textbf{NEW} ($\forall d{\ge}2$):\\$1$ binary cut vs.\\$2^{\Omega(L_{\mathrm{LP}}/d)}$ $M$-bdd};
\end{scope}

\node[font=\scriptsize\bfseries, anchor=west] at (16.50, 5.66) {2.\ Boolean $[0,1]^N$:};
\begin{scope}[shift={(16.50, 4.00)}]
  \draw[draw=failred, very thick, fill=white] (0,0) rectangle (2.75, 1.40);
  \fill[failredfill, opacity=0.75] (0.04, 0.04) rectangle (2.71, 1.36);
  \fill[pattern=north east lines, pattern color=failred!55, opacity=0.75] (0.04, 0.04) rectangle (2.71, 1.36);
  \draw[black, very thick, fill=white] (0.40, 0.44) -- (2.35, 0.68) -- (2.15, 1.26) -- (0.62, 1.06) -- cycle;
  \node[font=\scriptsize\bfseries, text=failred!65!black] at (1.38, 0.86) {$I_j \subseteq P$};
  \node[font=\scriptsize\bfseries, text=failred!65!black, fill=white, inner sep=1.2pt] at (1.38, 0.21) {$\mu_d(P{\setminus}I_j){=}0$};
\end{scope}
\node[newok, text width=8.72cm, align=center, minimum height=0.72cm, anchor=west] at (10.35, 3.12) {\textbf{NEW} tight matching bounds: $O_d(\log K)$ $M$-bounded $\mathrm{SP}$ depth\\vs.\ $\Theta_d(K/M^{d-1})$ split-normal $\mathrm{CG}/\mathrm{SC}$ rank};

\node[newok, text width=8.95cm, align=center, minimum height=0.66cm, anchor=west] at (0.35, 1.35) {\textbf{NEW:} $P_{\mathrm{int}}(d,K)$: $1$ binary cut\\vs.\ $> K/(2k(2dM)^{d-1})$ in $\mathrm{Res}(\mathrm{SoS})/\mathrm{Cross}_k$};
\node[barrier, text width=8.95cm, align=center, minimum height=0.66cm, anchor=east] at (19.25, 1.35) {Boolean barrier: $1$ unit slab covers\\$100\%$ $\mu_d$-measure of any pos.-dim.\ $0$--$1$ $P$};

\end{tikzpicture}%
}
\caption{\figonecaption\ Light green boxes denote prior results; dashed grey boxes (\textbf{?}) denote open or limited regimes; darker hatched green boxes (\textbf{NEW}) denote our new theorems; double-bordered rose boxes denote impossibility and lower-bound barriers ($\perp_{\exp}$: bidirectional exponential/superpolynomial incomparability; $^*$: unary coefficients; $D$: Atserias--Dalmau Resolution width; $L_{\mathrm{LP}}$: LP bit-length). Panel~(a): unary width-$3$/width-$2$ $\mathrm{Res}(\mathrm{CP}^*)$ on directed $\mathrm{Tseitin}_p$, bounded-blowup compilers, and all-field polynomial monomial-size $\mathrm{NS}/\F,\mathrm{PCR}/\F \perp_{\exp} \mathrm{CP},\mathrm{SC},\mathrm{SP}^*$. Panel~(b): universal all-characteristic DAG semantic width lifting across every field $\F$ and three Boolean CNF separations. Panel~(c): full-dimensional integer Eisenstein $1$-vs.-$2^{\Omega(L_{\mathrm{LP}}/d)}$ cliffs, tight matching bounds, and the exact $[0,1]^N$ unit-slab measure barrier.}
\label{fig:before-after}
\end{figure}

\section{Introduction}\label{sec:intro}

Automated reasoning engines and discrete optimization solvers certify that impossible logical or combinatorial configurations have no solution using two fundamentally different mathematical languages. \emph{Geometric} proof systems---such as Chv\'atal--Gomory ($\mathrm{CG}$) Cutting Planes ($\mathrm{CP}$), Split Cuts ($\mathrm{SC}$), Gomory Mixed-Integer ($\mathrm{GMI}$) cuts, Mixed-Integer Rounding ($\mathrm{MIR}$) cuts, and branch-and-cut / Stabbing Planes ($\mathrm{SP}$)~\cite{Chv73,CKS90,BFIKPPR18,DT20,FGI+21}---represent discrete constraints as linear inequalities and slice away fractional space using integer rounding or integer disjunctions. \emph{Algebraic} and \emph{linear-equation} proof systems---such as Nullstellensatz ($\mathrm{NS}/\F$), Polynomial Calculus ($\mathrm{PC}/\F$, $\mathrm{PCR}/\F$), Sum-of-Squares ($\mathrm{SoS}$), and Resolution over linear equations ($\mathrm{Res}(\mathrm{lin}_{\F})$)~\cite{IPS99,AR01,Gri01,RT08,PT21}---manipulate polynomial identities or disjunctions of affine equations over fields or rings.

Since Cook and Reckhow~\cite{CR79} launched propositional proof complexity as a central pillar of the $\mathrm{P}$ versus $\mathrm{NP}$ program (surveyed in Kraj\'i\v{c}ek's monograph~\cite{Kra19}), a driving goal of the field has been to determine the exact simulation and separation boundaries between these paradigms. Four concrete structural questions have stood out at the interface between geometric and algebraic proof systems:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Minimal width and modulus generality in Resolution over Cutting Planes:} Kraj\'i\v{c}ek~\cite{Kra98} introduced $R(\mathrm{CP})$ (written $\mathrm{Res}(\mathrm{CP})$ below) to combine clause-based branching with integer linear inequalities, and Hirsch and Kojevnikov~\cite{HK06} (building on~\cite{GHP02}) showed that width-$4$ unary $\mathrm{Res}(\mathrm{CP}^*)$ refutes undirected mod-$2$ Tseitin formulas in polynomial size. Can this be tightened to width~$3$ (or width~$2$ with split-case elimination) across \emph{every} integer modulus $p \ge 2$ on directed graphs without division in the dynamic program, and do bounded-width $\mathrm{Res}(\mathrm{lin}_{\Z})$ and general binary cut systems (Split Cuts $\mathrm{SC}$, Cross Cuts $\mathrm{Cross}$, and $k$-Simplicial Cuts $\mathrm{Simp}_k$) compile into bounded-width $\mathrm{Res}(\mathrm{CP})$ without coefficient or multiplier blowup?
  \item \emph{Explicit polynomial monomial-size all-field separations:} G\"o\"os, Kamath, Robere, and Sokolov~\cite{GKRS19} introduced the lifted integer flow-conservation formula $F_{G,\R}^{\mathrm{bool}} \circ \mathrm{IND}_m$ and combined it with~\cite{GGKS18} to separate degree-$O(\log n)$ all-field $\mathrm{NS}/\F$ from Cutting Planes at large constant degree. Because degree $O(\log n)$ alone implies only quasipolynomial $N^{O(\log n)}$ monomial count, can one obtain a self-contained fixed-degree width proof together with explicit \emph{polynomial monomial-size} $\mathrm{PCR}/\F$, twin-variable static Nullstellensatz ($\mathrm{NSR}/\F$), and twin-free $\mathrm{NS}/\F$ refutations over every field $\F$ that are exponentially/superpolynomially incomparable with semantic $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and unary $\mathrm{SP}^*$?
  \item \emph{Field-universal DAG width lifting for $\mathrm{Res}(\mathrm{lin}_{\F})$:} Over $\F_2$, width lower bounds for Resolution over parities ($\mathrm{Res}(\oplus)$) follow either by compiling into $\mathrm{PC}/\F_2$ degree~\cite{GK18,IS20} or via direct $\F_2$-rank analysis on the bit pigeonhole principle ($\mathrm{BPHP}$)~\cite{EGI25} (see also~\cite{BI25} for bounded depth). Over characteristic~$0$ and general prime fields, however, $\mathrm{PC}$ degree reductions fail~\cite{PT21}, and prior directed-acyclic-graph (DAG) lower bounds applied only to non-conjunctive-normal-form (non-CNF) exponential-coefficient formulas~\cite{PT21,Part22} or tree-like bounded-line-pool models~\cite{dREGR26}. Is there a uniform DAG-like semantic width-lifting theorem working simultaneously across \emph{every} field characteristic?
  \item \emph{Exact integer coefficient cliffs versus the Boolean cube:} In fixed dimension $d$, Bhardwaj and Narayanan~\cite{BN26} recently proved that unrestricted binary split cuts always admit polynomial-length refutations (in the linear-program bit-length $L_{\mathrm{LP}}$) of any bounded rational integer-empty polyhedron (rational polytope; cf.~\cite{CCT87,Dash10}). Conversely, how severely does bounding integrality coefficients by $M$ blow up proof length in fixed dimension $d \ge 2$ against strong semantic systems such as real-semantic $\mathrm{Res}(\mathrm{SoS})$ and $k$-branch Cross Cuts ($\mathrm{Cross}_k$), and why do volume/slab-measure lower bounds break down on Boolean $0$--$1$ polytopes~\cite{HK06}?
\end{enumerate}

\subsection{Summary of main results}\label{subsec:summary}

We answer all four questions in four self-contained theorems (visualized in Figure~\ref{fig:before-after} and summarized before-and-after in Table~\ref{tab:before-after}). Specifically, Theorems~\ref{thm:rescp-tseitin} and~\ref{thm:flow-lifting} establish width-$3$/width-$2$ unary $\mathrm{Res}(\mathrm{CP}^*)$ refutations of directed $\mathrm{Tseitin}_p$ ($\forall p \ge 2$) with bounded-blowup compilers (no variable-coefficient growth from $w\text{-}\mathrm{Res}(\mathrm{lin}_{\Z})$ and zero multiplier-magnitude blowup from cut systems) and polynomial monomial-size all-field $\mathrm{NS}/\F, \mathrm{PCR}/\F$ bidirectional exponential/superpolynomial incomparability; Theorem~\ref{thm:hall-width} proves universal $\Omega(\min(\operatorname{char}(\F)-1, \sqrt{D}))$ DAG semantic width lifting for $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ across every field (at fixed arity $r$ and base width $w_0$ with $D \ge r w_0$); and Theorem~\ref{thm:eisenstein} isolates the Boolean Lebesgue-measure barrier alongside full-dimensional integer Eisenstein polytopes $P_{\mathrm{int}}(d, K)$ exhibiting a $1$-versus-$2^{\Omega(L_{\mathrm{LP}}/d)}$ binary-versus-$M$-bounded cliff for fixed $k$ and $K \ge (2dM)^{2d}$.

\begin{table}[t]
\centering
\caption{Before-and-after summary of the four main results (Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein}; $\perp_{\exp}$: bidirectional exponential/superpolynomial incomparability).}
\label{tab:before-after}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.15cm}>{\raggedright\arraybackslash}p{4.80cm}>{\raggedright\arraybackslash}p{5.95cm}>{\raggedright\arraybackslash}p{1.25cm}@{}}
\toprule
Result Cluster & Best Prior State & This Paper & Where \\
\midrule
Unary $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_p$ \& compilers & Width-$4$ unary refutation of undirected $\mathrm{Tseitin}_2$~\cite{HK06}; $R(\mathrm{lin}) \ge_p R(\mathrm{CP}^*)$~\cite{RT08}; $0$--$1$ split simulation~\cite{HK06}. & Width-$3$ (and width-$2$ with $\mathrm{SC}^*$) $O_p(n^2)$ unary refutations of directed $\mathrm{Tseitin}_p$ ($\forall p \ge 2$, zero $\mathrm{DIV}$ for $p \in \{2,3\}$); bounded-blowup compilers from $w\text{-}\mathrm{Res}(\mathrm{lin}_\Z)$, $\mathrm{SC}$, $\mathrm{Cross}$, $\mathrm{Simp}_k$. & Thm.~\ref{thm:rescp-tseitin} \\
\addlinespace[3pt]
All-field $\mathrm{NS}/\F, \mathrm{PCR}/\F$ vs.\ $\mathrm{CP}, \mathrm{SC}, \mathrm{SP}^*$ & Degree-$O(\log n)$ (quasipoly.\ size) all-field $\mathrm{NS}/\F$ vs.\ $\mathrm{CP}$ on lifted flow at large const.\ degree~\cite{GKRS19,GGKS18}. & Direct fixed-degree-$6$ width proof + explicit $\operatorname{poly}(n)$ monomial-size $\mathrm{PCR}/\F, \mathrm{NSR}/\F, \mathrm{NS}/\F$ ($\forall \F$) vs.\ $2^{\Omega(n)}$ semantic $\mathrm{CP}/\mathrm{SC}$ \& $2^{\Omega(\sqrt{n})}$ $\mathrm{SP}^*$; bidirectional $\perp_{\exp}$. & Thm.~\ref{thm:flow-lifting} \\
\addlinespace[3pt]
DAG semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ width lifting & $\F_2$ width via $\mathrm{PC}/\F_2$~\cite{GK18,IS20} or direct $\mathrm{BPHP}$~\cite{EGI25}; char~$0$ only non-CNF~\cite{PT21,Part22} or tree-like bounded-line~\cite{dREGR26}. & Universal DAG semantic bound\newline\rule{0pt}{2.7ex}$w > \min(\operatorname{char}(\F)-1, \sqrt{(D-rw_0)/(r+1)})$ over \emph{every} field $\F$; CNF separations vs.\ $\mathrm{CP}^*$, $\mathrm{NS}/\mathrm{PCR}/\mathrm{SoS}$, and cross-prime $\F_p$. & Thm.~\ref{thm:hall-width} \\
\addlinespace[3pt]
Integer coefficient cliffs \& $0$--$1$ barrier & Fixed-$d$ unrestricted binary split cuts are $\operatorname{poly}(L_{\mathrm{LP}})$~\cite{BN26}; prior high-rank strips irrational~\cite{Chv73,CKS90} or $d=2$~\cite{DT20}. & Exact integer full-dim.\ $P_{\mathrm{int}}(d,K)$ ($\forall d \ge 2$): $1$-cut binary vs.\ $2^{\Omega(L_{\mathrm{LP}}/d)}$ $M$-bounded $\mathrm{Res}(\mathrm{SoS})/\mathrm{Cross}_k$; $O_d(\log K)$ $\mathrm{SP}$ depth vs.\ $\Theta_d(K/M^{d-1})$ split-normal $\mathrm{CG}/\mathrm{SC}$ rank; $0$--$1$ Lebesgue barrier. & Thm.~\ref{thm:eisenstein} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Organization}\label{subsec:org}

Section~\ref{sec:geom-alg} proves Theorem~\ref{thm:rescp-tseitin} (constant-width $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_p$ and bounded-blowup compilers) and Theorem~\ref{thm:flow-lifting} (residual-cut flow lifting and polynomial monomial-size all-field incomparability), illustrated in Figure~\ref{fig:separation-map}. Section~\ref{sec:hall-width} proves Lemma~\ref{lem:hall-chain} and Theorem~\ref{thm:hall-width} (field-universal Hall-chain width lifting and CNF separations). Section~\ref{sec:eisenstein} proves Theorem~\ref{thm:eisenstein} (the Boolean Lebesgue-measure barrier and full-dimensional integer Eisenstein cliffs), illustrated in Figure~\ref{fig:eisenstein-slabs} and collected in Table~\ref{tab:proof-map}. Section~\ref{sec:discussion} discusses natural open directions and summarizes the companion expanded edition~\cite{Goel2026P4bExpanded}.

\section{Geometric versus Algebraic Proof Separations and Compilers}\label{sec:geom-alg}

We begin by resolving two structural boundaries between geometric cutting-plane systems and algebraic proof systems (mapped in Figure~\ref{fig:separation-map}): first, tightening unary Resolution over Cutting Planes ($\mathrm{Res}(\mathrm{CP}^*)$) on modular Tseitin formulas down to width~$3$ (and width~$2$ with split-case elimination) for every integer modulus $p \ge 2$ together with bounded-blowup compilers from integer linear-equation and cut systems; and second, upgrading the logarithmic-degree lifted flow separation of~\cite{GKRS19,GGKS18} to explicit polynomial monomial-size all-field $\mathrm{NS}/\F$ and $\mathrm{PCR}/\F$ refutations establishing bidirectional exponential/superpolynomial incomparability against semantic $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and unary $\mathrm{SP}^*$.

\subsection{Constant-width \texorpdfstring{$\mathrm{Res}(\mathrm{CP}^*)$}{Res(CP*)} on \texorpdfstring{$\mathrm{Tseitin}_p$}{Tseitin\_p} and bounded-blowup compilers}\label{subsec:rescp-tseitin}

Following Kraj\'i\v{c}ek~\cite{Kra98}, a line of \emph{$k$-normal-form Resolution over Cutting Planes ($k\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$)} is a disjunction $C = L_1 \lor \dots \lor L_r$ ($r \le k$) of integer linear inequalities $L_i : \mathbf{a}_i^\top \mathbf{x} \ge b_i$, starting from the input clauses (encoded as $\sum_i \ell_i \ge 1$) and the Boolean box axioms $x_j \ge 0$ and $-x_j \ge -1$, with rules:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \emph{Integer Split Axiom:} $(h(\mathbf{x}) \le 0) \lor (h(\mathbf{x}) \ge 1)$ for any integer linear form $h(\mathbf{x}) = \mathbf{a}^\top \mathbf{x} - d$;
  \item \emph{In-Clause Positive Linear Combination ($\mathrm{ADD}/\mathrm{SCALE}$):} from $C \lor (L_1)$ and $D \lor (L_2)$ ($\alpha, \beta \in \Z_{>0}$), derive $C \lor D \lor (\alpha L_1 + \beta L_2)$ (provided the deduplicated width is $\le k$), deduplicating identical disjuncts and dropping any syntactically false $0 \ge c$ ($c > 0$);
  \item \emph{In-Clause Division ($\mathrm{DIV}\,c$):} from $C \lor (c\mathbf{a}^\top \mathbf{x} \ge b)$ ($c \in \Z_{\ge 2}$), derive $C \lor (\mathbf{a}^\top \mathbf{x} \ge \lceil b / c \rceil)$, deduplicating identical disjuncts;
  \item \emph{Weakening:} from $C$ ($|C| < k$), derive $C \lor L$.
\end{enumerate}
The unary subsystem $k\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ bounds all coefficients by $\operatorname{poly}(n, S)$ (unary representation). Its sound split-case extension $k\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^* + \mathrm{SC}^*)$ (coinciding with unary split cuts $\mathrm{SC}^*$ at $k = 1$) additionally permits \emph{Width-$k$ Split-Case Elimination}: for any unary integer linear form $h$, if a clause $C$ of width $\le k$ is derivable in $k\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ from current lines $\Pi \cup \{h \le 0\}$ and also from $\Pi \cup \{h \ge 1\}$, infer $C$ (charging both branch sub-derivations). For dynamic cutting-plane systems, each step of Split Cuts ($\mathrm{SC}$), Cross Cuts ($\mathrm{Cross} = \mathrm{Cross}_2$), or $k$-Simplicial Cuts ($\mathrm{Simp}_k$) derives a linear inequality $g_j \ge 0$ from integer-cleared nonnegative Farkas combinations of earlier lines certifying validity on every branch of the split $(h \le 0) \lor (h \ge 1)$, the four quadrants of $(h_1, h_2)$, or the $(k + 1)$-branch simplicial disjunction $\bigvee_{i=1}^k(h_i \le 0) \lor \bigwedge_{i=1}^k(h_i \ge 1)$, respectively; $L_{\mathrm{bit}}$ denotes the maximum bit-length of any inequality or Farkas multiplier in the input refutation. For a directed graph $G = (V, A)$ with integer vertex charges $b : V \to \Z/p\Z$, the CNF $\mathrm{Tseitin}_p(G, b)$ encodes at each vertex $v \in V$ the modular flow constraint $Y_v := \sum_{a \in \delta^+(v)} x_a - \sum_{a \in \delta^-(v)} x_a \equiv b_v \pmod p$ by forbidding every falsifying local $0$--$1$ assignment on $\delta^+(v) \cup \delta^-(v)$ (and analogously $\sum_{e \in \delta(v)} x_e \equiv b_v \pmod 2$ for undirected $\mathrm{Tseitin}_2(G, b)$).

Hirsch and Kojevnikov~\cite{HK06} (building on Grigoriev, Hirsch, and Pasechnik~\cite{GHP02}) established polynomial-size unary refutations of undirected $d$-regular $\mathrm{Tseitin}_2(G, b)$ in width-$4$ $\mathrm{Res}(\mathrm{CP}^*)$ and simulated $0$--$1$ Lov\'asz--Schrijver cuts in Resolution over linear programs ($R(\mathrm{LP})$), while Raz and Tzameret~\cite{RT08} constructed polynomial-size refutations of $\mathrm{Tseitin}_p$ in bounded-depth Resolution over linear equations ($R^0(\mathrm{lin})$) and proved the simulation $R(\mathrm{lin}) \ge_p R(\mathrm{CP}^*)$ (asking whether the converse holds). Theorem~\ref{thm:rescp-tseitin}(a) refines~\cite{HK06} down to \emph{width~$3$} (and \emph{width~$2$} with split-case elimination) and extends from undirected mod-$2$ Tseitin to \emph{directed $\mathrm{Tseitin}_p$ for every integer modulus $p \ge 2$} with zero $\mathrm{DIV}$ in the dynamic program (and literally zero $\mathrm{DIV}$ in the entire refutation for $p \in \{2, 3\}$); Theorem~\ref{thm:rescp-tseitin}(b) supplies a bounded-width, no-variable-coefficient-growth converse to~\cite{RT08} alongside zero-multiplier-blowup compilers extending~\cite{HK06} to general binary-weight $\mathrm{SC}$, $\mathrm{Cross}$, and $\mathrm{Simp}_k$.

\begin{theorem}[Constant-width $\mathrm{Res}(\mathrm{CP}^*)$ refutations of $\mathrm{Tseitin}_p$ and bounded-blowup compilers]\label{thm:rescp-tseitin}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Directed $\mathrm{Tseitin}_p(G, b)$ ($\forall p \ge 2$) and undirected $3$-regular $\mathrm{Tseitin}_2(G, b)$:} Let $p \ge 2$ be any fixed integer, and let $G = (V, A)$ be any $n$-vertex directed graph with $d^+(v) + d^-(v) = \max(3, p)$ at every vertex (realized by simple bipartite expander digraphs for all $p \ge 2$ via~\cite{MSS15}: $3$-regular bipartite $(2, 1)/(1, 2)$ for $p \in \{2, 3\}$; $p$-regular bipartite $(\frac{p+1}{2}, \frac{p-1}{2})\,/\,(\frac{p-1}{2}, \frac{p+1}{2})$ for odd $p \ge 3$; $(p/2, p/2)$-regular for even $p \ge 4$). Whenever $\sum_{v=1}^n b_v \not\equiv 0 \pmod p$, the CNF encoding $\mathrm{Tseitin}_p(G, b)$ admits both an explicit $3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ refutation and a $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^* + \mathrm{SC}^*)$ refutation of $O(p n^2 + p 2^p n)$ lines, with max variable coefficient $\le 1$ on all dynamic-programming (DP) lines, local max variable coefficient $\le \max(2, p - 1)$, zero $\mathrm{DIV}$ in the DP loop, and literally zero $\mathrm{DIV}$ in the entire refutation for $p \in \{2, 3\}$. On any $n$-vertex $3$-regular undirected graph $G = (V, E)$ ($m = \frac{3}{2}n$) with $\sum_v b_v \equiv 1 \pmod 2$, $\mathrm{Tseitin}_2(G, b)$ admits $O(n^2)$-line refutations in $3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ and $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^* + \mathrm{SC}^*)$ with max coefficient $2$ and only $2(m + 1)$ final-layer $\mathrm{DIV}\,2$ steps. At $p = 2$ on $3$-regular expanders, this sharpens the width-$4$ separation of~\cite{HK06} to width~$3$, exponentially separating $3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ from Resolution~\cite{Urq87,BSW01}, $\mathrm{PCR}/\Q$~\cite{BGIP01,AR01}, $\mathrm{PCR}/\F_q$ for every odd prime $q$~\cite{BGIP01,AR01}, and bounded-degree $\mathrm{SoS}$~\cite{Gri01,Sch08}.
  \item \emph{Bounded-blowup polynomial compilers:} Every size-$S$, width-$w$ ($w \ge 1$) $\mathrm{Res}(\mathrm{lin}_{\Z})$ refutation~\cite{RT08,PT21} compiles into $w\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$ of size $O(2^w S)$ with no larger max variable coefficient (preserving unary weights). Moreover, unrestricted binary-weight refutations of size $S$ in Split Cuts ($\mathrm{SC}$), Cross Cuts ($\mathrm{Cross} = \mathrm{Cross}_2$), and $k$-Simplicial Cuts ($\mathrm{Simp}_k$) compile with \emph{zero} dependence on multiplier magnitudes into $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$, $3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$, and $(k + 1)\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$ respectively, each in $O(k S(m + S))$ lines and $O(L_{\mathrm{bit}} + \log(m + S + k))$ bit-length.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Order $V = \{1, \dots, n\}$. At each vertex $v$ with $Y_v := \sum_{a \in \delta^+(v)} x_a - \sum_{a \in \delta^-(v)} x_a$ (or $\sum_{e \in \delta(v)} x_e$ for undirected $3$-regular $\mathrm{Tseitin}_2$), setting $z_i := x_i$ ($i \le d^+(v)$) and $z_{d^+(v)+j} := 1 - y_j$ ($j \le d^-(v)$) gives $S_v := \sum_{i=1}^{d(v)} z_i = Y_v + d^-(v) \in \{0, \dots, d(v)\}$ ($d(v) = \max(3, p)$), so $Y_v \equiv b_v \pmod p$ allows at most two integer values $r_1 \le r_2$ ($r_2 - r_1 = p$ if $r_1 < r_2$). Note the $2$-line width-$2$ zero-$\mathrm{DIV}$ resolution gadget: combining $(z_k \le 0) \lor (z_k \ge 1)$ with $A + z_k \ge 1$ and $A + (1 - z_k) \ge 1$ derives $A \ge 1$ (or the empty clause $\bot$ when $A$ is the empty sum, since Rule~2 drops the syntactically false $0 \ge 1$) in width~$2$, max coeff~$1$, zero $\mathrm{DIV}$. Using this gadget on the $d(v)$ incident variables derives $(L_{\mathrm{lo}}): Y_v \ge r_1$, $(L_{\mathrm{hi}}): Y_v \le r_2$, and (when $r_1 < r_2$) $(V_v): (Y_v \le r_1) \lor (Y_v \ge r_2)$ in $O(p 2^p)$ lines per vertex:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item For $p = 2$, $d(v) = 3$, $S_v \in \{0, 2\}$: adding $2(z_i \ge 1)$ to $z_j + z_k - z_i \ge 0$ inside $(z_i \le 0) \lor (z_i \ge 1)$ yields $(z_i \le 0) \lor (S_v \ge 2)$ ($i = 1, 2, 3$); summing the three on $(z_i \le 0)$ gives $(S_v \le 0) \lor (S_v \ge 2)$ in $5$ lines, max coeff~$2$, zero $\mathrm{DIV}$ (and symmetrically for $S_v \in \{1, 3\}$).
  \item For $p = 3$, $d(v) = 3$: if $S_v \in \{0, 3\}$, resolving derives the binary clauses $z_i - z_1 \le 0$ and $z_1 - z_i \le 0$ ($i \in \{2, 3\}$); a two-stage sum on $(z_1 \le 0) \lor (z_1 \ge 1)$ first adds $z_i - z_1 \le 0$ on $(z_1 \le 0)$ to obtain $(z_i \le 0) \lor (z_1 \ge 1)$ and sums over $i = 1, 2, 3$ to get $(S_v \le 0) \lor (z_1 \ge 1)$, then adds $z_1 - z_i \le 0$ on $(z_1 \ge 1)$ to obtain $(S_v \le 0) \lor (z_i \ge 1)$ and sums over $i = 1, 2, 3$ to derive $(S_v \le 0) \lor (S_v \ge 3)$ with max coeff~$1$, zero $\mathrm{DIV}$. If $S_v = 1$, resolving to $z_i + z_j \le 1$ ($i < j$) and adding $z_2 + z_3 \le 1$ to $(z_1 \le 0) \lor (z_1 \ge 1)$, then $z_1 + z_2 \le 1$ and $z_1 + z_3 \le 1$ on $(z_1 \ge 1)$, summing on $(z_2 \le 0), (z_3 \le 0)$, and adding $z_1 \le 1$ derives $S_v \le 1$ in $5$ width-$2$ lines, max coeff~$1$, zero $\mathrm{DIV}$ ($S_v = 2$ by complement symmetry).
  \item For general $p \ge 4$, $d(v) = p$: when $S_v \in \{0, p\}$, the same two-stage sum on $(z_1 \le 0) \lor (z_1 \ge 1)$ derives $(S_v \le 0) \lor (S_v \ge p)$ in $O(p 2^p)$ zero-$\mathrm{DIV}$ lines. When $S_v = r \in \{1, \dots, p - 1\}$ is unique, we derive all $\binom{p}{r+1}$ minimal clauses $\sum_{i \in T} z_i \le r$ ($|T| = r + 1$) in $\le p 2^p$ lines by \emph{ordered variable elimination} over $k = p, p - 1, \dots, 1$: at level~$k$, maintain all clauses forbidding $(z_i = 1\;\forall i \in A,\; z_j = 0\;\forall j \in B)$ with $|A| \ge r + 1$, $A \cap B = \emptyset$, $B \subseteq [k]$, and $A \cup B \supseteq [k]$ (no free variables in $[k]$ and no $B$-variables above~$k$). Each variable has two states per level ($A$ vs.\ $B$ on $[k]$; $A$ vs.\ free on $\{k+1, \dots, p\}$), so at most $2^p$ clauses exist at level~$k$, and stepping $k \to k - 1$ applies the $2$-line resolution gadget to $(A' \cup \{k\}, B')$ and $(A', B' \cup \{k\})$ whenever $k \notin A'$, reaching all $\binom{p}{r+1}$ minimal clauses at $k = 0$ in $O(p 2^p)$ lines. Inducting $s = r + 2, \dots, p$ by summing all $s$ subsets $T \subset U$ ($|U| = s$) and applying $\mathrm{DIV}\,(s - 1)$ (valid since $s - 1 \ge r + 1 > r \implies \lfloor \frac{sr}{s - 1} \rfloor = r$) then derives $S_v \le r$ (and symmetrically $S_v \ge r$) in $\sum_{s=r+2}^p s\binom{p}{s} \le p 2^{p-1}$ lines with local max coeff $\le p - 1$.
\end{itemize}
Now set partial sums $S_k := \sum_{v=1}^k Y_v$ ($S_0 := 0$) and $B_k := \sum_{v=1}^k b_v \bmod p$ with box range $[-\Delta^-_k, \Delta^+_k]$ ($\Delta^\pm_k \le \max(3, p)k$). In directed $G$, every arc with both endpoints in $[k]$ cancels, so every variable coefficient of $S_k$ lies in $\{-1, 0, +1\}$. Induct on $k = 0, \dots, n$ to derive the width-$2$ clause $C_{k, t} := (S_k \le t - 1) \lor (S_k \ge t + 1)$ for all $t \in [-\Delta^-_k, \Delta^+_k]$ with $t \not\equiv B_k \pmod p$. For $k \to k + 1$ ($S_{k+1} = S_k + Y$, $Y := Y_{k+1}$): for each allowed $r \in \{r_1, r_2\}$, $C_{k, t - r}$ is derived by the inductive hypothesis (or weakened from box bounds using $c(0 \ge -1)$ derived from $x_j \ge 0$ and $-x_j \ge -1$ if $t - r$ lies outside $[-\Delta^-_k, \Delta^+_k]$). If $Y = r_1$ is unique, add $(Y \le r_1)$ to disjunct~$1$ and $(Y \ge r_1)$ to disjunct~$2$ of $C_{k, t - r_1}$. If $Y \in \{r_1, r_2\}$:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
  \item Combine $C_{k, t - r_1}$ with $(Y \ge r_1)$ on disjunct~$2$: $(A_1) : (S_k \le t - r_1 - 1) \lor (S_{k+1} \ge t + 1)$ [width $2$].
  \item Combine $(A_1)$ with $(V_{k+1}) = (Y \le r_1) \lor (Y \ge r_2)$: $(A_2) : (S_{k+1} \le t - 1) \lor (S_{k+1} \ge t + 1) \lor (Y \ge r_2)$ [width $3$].
  \item Combine $C_{k, t - r_2}$ with $(Y \le r_2)$ on disjunct~$1$: $(B_1) : (S_{k+1} \le t - 1) \lor (S_k \ge t - r_2 + 1)$ [width $2$].
  \item Combine $(B_1)$ with $(A_2)$ on $(S_k \ge t - r_2 + 1)$ and $(Y \ge r_2)$ (merging duplicates): $C_{k+1, t}$ [width $2$].
\end{enumerate}
In $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^* + \mathrm{SC}^*)$, invoke width-$2$ split-case elimination on $h := Y - r_1$: branch $Y \le r_1$ adds to $(A_1)$ to give $C_{k+1, t}$; branch $Y \ge r_1 + 1$ cancels $(Y \le r_1)$ in $(V_{k+1})$ to get $Y \ge r_2$, then adds to $(B_1)$ to give $C_{k+1, t}$ (max width~$2$). At $k = n$: in directed $G$, $S_n \equiv 0$ and $0 \not\equiv B_n \pmod p$, so $C_{n, 0} \equiv \bot$; in undirected $3$-regular $G$, $S_n = 2\sum_{e \in E} x_e$ and $B_n$ is odd, so applying $\mathrm{DIV}\,2$ to both disjuncts of $C_{n, 2r}$ ($r = 0, \dots, m$; $2(m + 1)$ divisions) telescopes $\sum_{e} x_e \ge 0$ to $\sum_e x_e \ge m + 1$, contradicting $\sum_e x_e \le m$.

(b) For $w\text{-}\mathrm{Res}(\mathrm{lin}_{\Z})$: encode each width-$r$ clause $\bigvee_{i=1}^r (L_i = 0)$ ($r \le w$) by the $2^r$ inequality clauses $\bigvee_{i=1}^r (\sigma_i L_i \ge 0)$ ($\sigma \in \{\pm 1\}^r$). Boolean axioms follow from $0 \le x_j \le 1$ and $(x_j \le 0) \lor (x_j \ge 1)$; for an input CNF clause $\sum_{i=1}^r \ell_i \ge 1$, any sign tuple with some $\sigma_i = -1$ weakens from $1 - \ell_i \ge 0$, while $\bigvee_{i=1}^r (\ell_i \ge 1)$ follows in $r - 1$ steps by adding $(\ell_i \le 0) \lor (\ell_i \ge 1)$; each linear-combination step on $L_1, L_2$ with $\alpha, \beta \in \Z \setminus \{0\}$ simulates for every $\rho \in \{\pm 1\}^{|C \cup D|}$ and $s \in \{\pm 1\}$ in one $\mathrm{ADD}/\mathrm{SCALE}$ step with multipliers $|\alpha|, |\beta|$; and division $cL = b \vdash L = b/c$ applies $\mathrm{DIV}\,c$ to both signs (when $c \nmid b$, $\lceil b/c \rceil = \lfloor b/c \rfloor + 1$, so adding $L \ge \lceil b/c \rceil$ and $-L \ge -\lfloor b/c \rfloor$ drops $0 \ge 1$). Total size is $O(2^w S)$ ($w \ge 1$) with no larger max variable coefficient.

For $\mathrm{Simp}_k$ (subsuming $\mathrm{SC}$ at $k = 1$): build the integer-cleared Farkas premises $(Q_i) : \alpha_i g_j + \lambda_i h_i \ge 0$ ($i \in [k]$) and $(Q_0) : \alpha_0 g_j + \sum_{i=1}^k \mu_i(1 - h_i) \ge 0$ ($\alpha_i, \alpha_0 \ge 0$; $\lambda_i, \mu_i \ge 0$; any positive Farkas slack $\delta > 0$ on the right-hand side is weakened via $\delta(0 \ge -1)$) from the $\le m + S$ prior lines in $O(k(m + S))$ width-$1$ $\mathrm{ADD}/\mathrm{SCALE}$ steps. (If any branch is infeasible, i.e.\ $\alpha_i = 0$ or $\alpha_0 = 0$ with positive constant RHS, combining it with the split axiom drops the syntactically false $0 \ge c$ directly and simplifies the remaining disjunction.) When $\alpha_i, \alpha_0 > 0$: if $\sum \mu_i = 0$ or some $\lambda_i = 0$ then one $\mathrm{DIV}$ derives $g_j \ge 0$ directly. Otherwise combine the split axioms $(h_i \le 0) \lor (h_i \ge 1)$ over $\{i : \mu_i > 0\}$ (scaling $h_i \ge 1$ by $\mu_i$) with $(Q_0)$ and apply $\mathrm{DIV}\,\alpha_0$ to obtain $(g_j \ge 0) \lor \bigvee_{\mu_i > 0}(h_i \le 0)$ [width $\le k + 1$], then cancel each $(h_i \le 0)$ sequentially via $\lambda_i(h_i \le 0) + (Q_i)$ (replacing $(h_i \le 0)$ by $(\alpha_i g_j \ge 0)$, keeping width $\le k + 1$) followed by $\mathrm{DIV}\,\alpha_i$ and merging duplicate $(g_j \ge 0)$, deriving $g_j \ge 0$ in $O(k)$ lines. For $\mathrm{Cross}$, given the four integer-cleared quadrant premises $(Q_{ab}) : \alpha_{ab} g_j + \lambda_{ab, 1}\tilde{h}_{1, a} + \lambda_{ab, 2}\tilde{h}_{2, b} \ge 0$ ($\tilde{h}_{r, 0} := h_r$, $\tilde{h}_{r, 1} := 1 - h_r$), combining $(Q_{00}), (Q_{01})$ with the two split axioms on $h_1, h_2$ derives $(g_j \ge 0) \lor (h_1 \ge 1) \lor (h_2 \ge 1)$ and $(g_j \ge 0) \lor (h_1 \ge 1) \lor (h_2 \le 0)$ [width~$3$], which combine to $(g_j \ge 0) \lor (h_1 \ge 1)$ [width~$2$]; symmetrically $(Q_{10}), (Q_{11})$ give $(g_j \ge 0) \lor (h_1 \le 0)$ [width~$2$], and one final combination cancels $h_1$ to derive $g_j \ge 0$ in $O(1)$ lines.
\end{proof}

\subsection{Residual-cut flow lifting and all-characteristic \texorpdfstring{$\mathrm{NS}/\F$, $\mathrm{PCR}/\F$}{NS/F, PCR/F} incomparability}\label{subsec:flow-lifting}

G\"o\"os, Kamath, Robere, and Sokolov~\cite{GKRS19} introduced the integer flow-conservation formula $F_{G,\R}^{\mathrm{bool}}$ lifted with $\mathrm{IND}_m$ and combined it with~\cite{GGKS18} to prove an all-field \emph{degree}-$O(\log n)$ Nullstellensatz versus $2^{n^{\Omega(1)}}$ Cutting Planes separation (deriving linear Resolution width at a large unspecified constant degree via Alekhnovich--Ben-Sasson--Wigderson robustness). Because degree $O(\log n)$ alone bounds monomial count only quasipolynomially ($N^{O(\log n)}$), Theorem~\ref{thm:flow-lifting} upgrades~\cite{GKRS19,GGKS18} in three ways: (i) a self-contained residual-cut giant strongly connected component (SCC) width proof directly at fixed degree~$6$; (ii) explicit \emph{polynomial monomial-size} refutations in $\mathrm{PCR}/\F$, $\mathrm{NSR}/\F$, and twin-free $\mathrm{NS}/\F$ over \emph{every} field $\F$; and (iii) bidirectional exponential/superpolynomial incomparability against semantic $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and unary $\mathrm{SP}^*$ (using~\cite{FGI+21}).

Let $H = (V, E)$ be an $n$-vertex ($n \ge 4$) $3$-regular expander with edge expansion $\alpha > 0$ ($|\delta_H(S)| \ge \alpha |S|$ for $1 \le |S| \le n/2$). Replacing each undirected edge $\{u, v\} \in E$ by both directed arcs $(u \to v)$ and $(v \to u)$ yields the $6$-regular symmetric directed expander $G = (V, A)$ ($|A| = 3n$, $d^+(v) = d^-(v) = 3$). Fix a source $s \in V$, set $b_v := \mathbf{1}[v = s]$, and define the width-$6$ \emph{Exact Integer Conservation CNF} $\mathrm{Flow}_0(G, s)$ on Boolean variables $\{x_a : a \in A\}$ as the conjunction over all $v \in V$ of the $\le 64$ clauses forbidding every local assignment $\vec{\gamma} \in \{0, 1\}^6$ with $Y_v(\vec{\gamma}) := \sum_{a \in \delta^+(v)} \gamma_a - \sum_{a \in \delta^-(v)} \gamma_a \neq b_v$ over $\Z$. Because $\sum_{v \in V} Y_v = 0 \neq 1 = \sum_v b_v$, $\mathrm{Flow}_0(G, s)$ is unsatisfiable. Recall that an \emph{Atserias--Dalmau $D$-extendable family}~\cite{AD08} for a CNF is a nonempty downward-closed family $\mathcal{H}$ of partial assignments of size $\le D$ that falsifies no input clause and is closed under $1$-variable extension whenever $|\rho| < D$ (implying Resolution width $W_{\mathrm{Res}} \ge D$), that $\mathrm{IND}_m(p, y) := y_{\mathrm{bin}(p)}$ ($p \in \{0, 1\}^d$, $y \in \{0, 1\}^m$, $m = 2^d$) is the index gadget, and that $\mathrm{NSR}/\F$ denotes twin-variable static Nullstellensatz over $\F$ (with formal complement variables $\bar{x}_i = 1 - x_i$).

\begin{theorem}[Residual-cut flow lifting and all-characteristic $\mathrm{NS}/\F$, $\mathrm{PCR}/\F$ incomparability]\label{thm:flow-lifting}
Let $\Phi_{\mathrm{flow}} := \mathrm{Flow}_0(G, s) \circ \mathrm{IND}_m$, where $\mathrm{IND}_m : \{0, 1\}^d \times \{0, 1\}^m \to \{0, 1\}$ ($d = \lceil c \log_2(3n) \rceil$, so $m = 2^d \in [(3n)^c, 2(3n)^c)$ for a sufficiently large constant $c$ per~\cite{GGKS18}) is the index gadget.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Linear Resolution width at fixed degree~$6$:} For all $n > 28 / \alpha$, $\mathrm{Flow}_0(G, s)$ admits an Atserias--Dalmau~\cite{AD08} $D$-extendable family with $D = \lceil \frac{\alpha n}{4} \rceil - 2 = \Omega(n)$, hence $W_{\mathrm{Res}}(\mathrm{Flow}_0(G, s)) \ge \lceil \frac{\alpha n}{4} \rceil - 2$.
  \item \emph{Universal polynomial monomial-size $\mathrm{NS}/\F$ and $\mathrm{PCR}/\F$ upper bound:} Over \emph{every} field $\F$ of every characteristic $p \ge 0$ (including $\Q$, $\R$, and every finite field $\F_p$), $\mathrm{PCR}/\F$ and twin-variable static $\mathrm{NSR}/\F$ refute $\Phi_{\mathrm{flow}}$ in $O(n m^6 \log m + n m \log n) = \operatorname{poly}(n)$ monomials and degree $6d + 6 = O(\log n)$ (and twin-free static $\mathrm{NS}/\F$ in $O(n m^{12}) = \operatorname{poly}(n)$ monomials at the same degree; likewise degree-$O(\log n)$ $\mathrm{SoS}$ over $\R$).
  \item \emph{All-fields bidirectional exponential/superpolynomial incomparability on Boolean CNFs:} Every refutation of $\Phi_{\mathrm{flow}}$ in semantic Cutting Planes (hence binary $\mathrm{CP}$, $\mathrm{CP}^*$, unrestricted binary $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and $1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$) requires size $2^{\Omega(n)}$, and every refutation in unary $\mathrm{SP}^*$ requires super-polynomial size $2^{\Omega(\sqrt{n})}$. Conversely, on the constant-degree bipartite expander Functional Pigeonhole Principle CNF $G\text{-}\mathrm{FPHP}^{n+1}_n$, unary $\mathrm{CP}^*$ (which translates with linear overhead into $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and $1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$) and unary $\mathrm{SP}^*$ both refute in $O(n)$ size and $O(1)$ max coefficient while twin-free Polynomial Calculus ($\mathrm{PC}/\F$), $\mathrm{PCR}/\F$, and static twin-free $\mathrm{NS}/\F$ require size $2^{\Omega(n)}$ over every field $\F$~\cite{IPS99,AR01,MN15}. Hence $\mathrm{NS}/\F$ and $\mathrm{PCR}/\F$ over \emph{every} field $\F$ are unconditionally incomparable with all these geometric/disjunctive systems on Boolean CNFs.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Put $D := \lceil \frac{\alpha n}{4} \rceil - 2$ ($n > 28/\alpha \implies D \ge 6$ and $D + 1 < \frac{\alpha n}{4}$ strictly, so $n - \frac{2(D + 1)}{\alpha} > \frac{n}{2} \ge 2$). For any flow $x \in \{0, 1\}^A$, let $G_x$ be the residual directed multigraph replacing each arc $a = (u \to w)$ by $(u \to w)$ if $x(a) = 0$ and $(w \to u)$ if $x(a) = 1$. Whenever $Y_v(x) = \mathbf{1}[v = s] - \mathbf{1}[v = t]$ for a sink $t \in V$, using $\sum_{v \in S} Y_v(x) = \sum_{a \in \delta^+_G(S)} x(a) - \sum_{a \in \delta^-_G(S)} x(a)$ yields the \emph{exact residual cut identity}
\[
  |\delta^+_{G_x}(S)| \;=\; |\delta^+_G(S)| - \sum_{v \in S} Y_v(x) \;=\; |\delta^+_G(S)| - \bigl(\mathbf{1}[s \in S] - \mathbf{1}[t \in S]\bigr) \;\ge\; |\delta^+_G(S)| - 1,
\]
and symmetrically $|\delta^-_{G_x}(S)| \ge |\delta^-_G(S)| - 1$. Deleting any $|E_0| \le D$ labeled residual arcs from $G_x$ and topologically ordering the strongly connected components (SCCs) $C_1, \dots, C_r$ of $G_x \setminus E_0$, let $j^*$ be minimal with $|C_1 \cup \dots \cup C_{j^*}| > n/2$. Both prefix $A_0 := C_1 \cup \dots \cup C_{j^* - 1}$ and suffix $B_0 := C_{j^* + 1} \cup \dots \cup C_r$ have size $\le n/2$ and zero incoming (resp.\ outgoing) arcs in $G_x \setminus E_0$, forcing $|A_0|, |B_0| \le \frac{D + 1}{\alpha}$. Hence $C^*(x, E_0) := C_{j^*}$ is the unique giant SCC of $G_x \setminus E_0$, of size $\ge n - \frac{2(D + 1)}{\alpha} > \frac{n}{2} \ge 2$.

Let $\mathcal{H}$ be the family of all partial assignments $\rho : E_0 \to \{0, 1\}$ ($|E_0| \le D$) admitting $(x, t)$ extending $\rho$ with $Y_v(x) = \mathbf{1}[v = s] - \mathbf{1}[v = t]$ and $t \in C^*(x, E_0)$. Clearly $\emptyset \in \mathcal{H}$ ($x \equiv \mathbf{0}, t = s$), and $\mathcal{H}$ is downward closed. For $1$-step extension ($E'_0 = E_0 \cup \{a^*\}$, $|E'_0| \le D$): if $t \in C^*(x, E'_0)$, keep $(x, t)$ and set $\rho'(a^*) := x(a^*)$; otherwise $|C^*(x, E_0)| > n/2$ and $|C^*(x, E'_0)| > n/2$ intersect, so choose a simple directed path $P : t \leadsto t'$ in $G_x \setminus E_0$ terminating at the \emph{first} vertex $t' \in C^*(x, E'_0)$. Because $P$ is simple, its underlying arcs in $A$ are pairwise distinct; flipping $x'(a) := 1 - x(a)$ along $P$ and setting $\rho'(a^*) := x'(a^*)$ updates $Y_v(x') = \mathbf{1}[v = s] - \mathbf{1}[v = t']$ while leaving $E_0$ untouched and leaving every arc inside $G_x[C^*(x, E'_0)] \setminus E'_0$ unflipped (since $P$ has no arc with both endpoints in $C^*(x, E'_0)$), so $t' \in C^*(x, E'_0) \subseteq C^*(x', E'_0)$. Finally, since every clause at vertex $v$ has width~$6$, falsifying one forces all $6$ arcs incident to $v$ into $E_0$, making $\{v\}$ a singleton SCC in $G_x \setminus E_0$ and forcing $v \neq t$ and $Y_v(x) = b_v$. By Atserias--Dalmau~\cite{AD08}, $W_{\mathrm{Res}}(\mathrm{Flow}_0(G, s)) \ge D$.

(b) For each arc $a \in A$, derive $A_a := \sum_{j \in \{0, 1\}^d} \chi_j(p^{(a)}) - 1 = 0$ ($\chi_j(p) := \prod_{j_r=1} p_r \prod_{j_r=0} \bar{p}_r$) in $O(m \log m)$ monomials and degree $d$ over every field $\F$. At each vertex $v \in V$ (incident arcs $e_1, e_2, e_3 \in \delta^+(v)$, $e_4, e_5, e_6 \in \delta^-(v)$) and pointer $6$-tuple $\vec{j} \in (\{0, 1\}^d)^6$, the lifted CNF axioms forbidding $w_v(\vec{\gamma}) := \gamma_1 + \gamma_2 + \gamma_3 - \gamma_4 - \gamma_5 - \gamma_6 - b_v \neq 0$ encode with $\ell(y, 1) := y$ and $\ell(y, 0) := \bar{y}$ (rewritten to $1 - y$ via $y + \bar{y} - 1 = 0$ in $O(1)$ steps per tuple for $\mathrm{NSR}/\F$ and $\mathrm{PCR}/\F$, and directly $1 - y$ in twin-free $\mathrm{NS}/\F$) as $C_{v, \vec{j}, \vec{\gamma}} := (\prod_{r=1}^6 \chi_{j_r}(p^{(e_r)}))\prod_{r=1}^6 \ell(y^{(e_r)}_{j_r}, \gamma_r) = 0$. The multilinear identity $\sum_{\vec{\gamma} : w_v(\vec{\gamma}) \neq 0} w_v(\vec{\gamma})\prod_{r=1}^6 \ell(y_r, \gamma_r) = y_1 + y_2 + y_3 - y_4 - y_5 - y_6 - b_v$ holds identically in $\Z[y_1, \dots, y_6]$, hence over \emph{every} field $\F$, deriving $P_{v, \vec{j}} := (\prod_{r=1}^6 \chi_{j_r}(p^{(e_r)}))(\sum_{r=1}^3 y^{(e_r)}_{j_r} - \sum_{r=4}^6 y^{(e_r)}_{j_r} - b_v) = 0$. Inner-to-outer factored balanced-tree summation across $r = 6, \dots, 1$ (e.g., summing $P_{v, \vec{j}}$ over $j_6 \in \{0, 1\}^d$ gathers $y_{j_6}^{(e_6)}$ into $E_{e_6}$ while factoring out $\sum_{j_6} \chi_{j_6}(p^{(e_6)}) = 1 + A_{e_6}$ on the remaining five terms) derives the $(6m + 1)$-monomial vertex equation $V_v := \sum_{a \in \delta^+(v)} E_a - \sum_{a \in \delta^-(v)} E_a - b_v = 0$ ($E_a := \sum_j \chi_j(p^{(a)}) y^{(a)}_j$) in $O(m^6 \log m)$ monomials and degree $6d + 6$. Summing $V_v$ over $v \in V$ cancels every $E_a$ identically over $\Z$, deriving $-1 = 0$ in $O(n m^6 \log m + n m \log n)$ monomials in $\mathrm{PCR}/\F$ and static twin-variable $\mathrm{NSR}/\F$ (expanding the factored telescopic sum multiplies at most $O(m^5)$ outer monomials per vertex---$m^5$ pointer tuples on $b_v$ and $m^{r-1}$ outer tuples times $O(m)$-monomial sums $E_{e_s}$---by the $O(m)$-monomial binary-tree certificate $\sum_{k=1}^d \sum_{b \in \{0, 1\}^{k-1}} \chi_b(p^{(e_r)}_{1\dots k-1})(p^{(e_r)}_k + \bar{p}^{(e_r)}_k - 1) = A_{e_r}$, staying within $O(n m^6) \le O(n m^6 \log m)$ monomials), and in $O(n m^{12})$ monomials in twin-free $\mathrm{NS}/\F$ via $\bar{p} = 1 - p$ (where $A_a \equiv 0$). Over $\R$, the resulting static $\mathrm{NS}/\R$ identity $-1 = \sum g_i f_i$ directly yields a degree-$(6d + 6)$ $\mathrm{SoS}$ refutation with zero square terms.

(c) By Part~(a) and the DAG-like lifting theorem of Garg, G\"o\"os, Kamath, and Sokolov~\cite{GGKS18}, every semantic $\mathrm{CP}$ (Triangle-DAG) refutation of $\Phi_{\mathrm{flow}}$ requires size $2^{\Omega(n)}$. Every binary split cut $g \ge 0$ (subsuming $\mathrm{GMI}/\mathrm{MIR}$~\cite{CL01}) is semantically implied over $\{0, 1\}^N$ by its two branch Farkas combinations $g + \lambda_1 h \ge 0$ and $g + \lambda_2(1 - h) \ge 0$ (each derivable in $O(m + S)$ positive combinations), and every rule of $1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ is a $2$-premise semantic $\mathrm{CP}$ step, so all of $\mathrm{CP}, \mathrm{SC}, \mathrm{GMI}, \mathrm{MIR}, 1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ require size $2^{\Omega(n)}$ on $\Phi_{\mathrm{flow}}$. By the quasipolynomial simulation of unary $\mathrm{SP}^*$ in $\mathrm{CP}$ due to Fleming et al.~\cite{FGI+21} (size $S$ simulating in $\mathrm{CP}$ size $S^{O(\log S + \log N)}$), every unary $\mathrm{SP}^*$ refutation requires $S = 2^{\Omega(\sqrt{n})}$. Conversely, on constant-degree expander $G\text{-}\mathrm{FPHP}^{n+1}_n$ (max hole degree $\Delta_V = O(1)$): (i) deriving each hole clique $S_j := \sum_{i=1}^j x_{u_i, v} \le 1$ inductively from the pairwise hole axioms via $(j - 2)S_{j-1} + \sum_{i=1}^{j-1}(x_{u_i, v} + x_{u_j, v} \le 1) \xrightarrow{\mathrm{DIV}\,(j-1)} S_j \le 1$ in $O(\Delta_V^2) = O(1)$ lines and summing with the $n + 1$ pigeon clauses refutes $G\text{-}\mathrm{FPHP}^{n+1}_n$ in $O(n)$ lines of unary $\mathrm{CP}^*$; and (ii) sequentially branching on $\sum_{u \in N(v)} x_{u, v} \le 1$ vs.\ $\ge 2$ for $v = 1, \dots, n$, refuting each $\ge 2$ branch in $O(2^{\Delta_V}) = O(1)$ variable splits via the pairwise hole axioms, yields an $O(n)$-size caterpillar-tree unary $\mathrm{SP}^*$ refutation whose final leaf contradicts the $n + 1$ pigeon clauses at the LP level; moreover, the $O(n)$-line unary $\mathrm{CP}^*$ refutation translates with linear overhead into $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and $1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$. Meanwhile $\mathrm{PC}/\F$ and $\mathrm{PCR}/\F$ require $\Omega(n)$ degree~\cite{AR01,MN15} and hence size $2^{\Omega(n)}$~\cite{IPS99} over every field $\F$; because multilinearizing any size-$S$ static twin-free $\mathrm{NS}/\F$ refutation of a bounded-width CNF with distinct variables in each clause yields an $O((n+1)(S+1)^2)$-monomial $\mathrm{PCR}/\F$ refutation, static twin-free $\mathrm{NS}/\F$ likewise requires monomial size $2^{\Omega(n)}$ over every field $\F$.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  sys/.style={draw=black!65, rounded corners=4pt, inner sep=5pt, align=center, font=\footnotesize\bfseries, minimum width=3.10cm, minimum height=0.96cm},
  geom/.style={sys, draw=okgreen, thick, fill=okgreenfill},
  alg/.style={sys, draw=accentblue, dashed, thick, fill=accentbluefill},
  hyb/.style={sys, draw=accentpurple, very thick, double=white, double distance=0.8pt, fill=accentpurplefill},
  sim/.style={-{Stealth[length=2.4mm]}, thick, okgreen!80!black},
  sep/.style={{Stealth[length=2.3mm]}-{Stealth[length=2.3mm]}, thick, failred!85!black, dashed},
  beat/.style={-{Stealth[length=2.4mm]}, thick, accentblue!85!black},
  lbl/.style={font=\scriptsize, fill=white, inner sep=1.8pt, align=center}
]

\node[geom] (rescp) at (0.0, 4.65) {$3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$\\[-1pt]\scriptsize (unary, width $3$)};
\node[geom] (rescp2) at (6.4, 4.65) {$2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*{+}\mathrm{SC}^*)$\\[-1pt]\scriptsize (unary, width $2$)};
\node[geom, minimum width=3.75cm] (nfcp) at (15.0, 4.65) {$w$-, $2$-, $3$-, $(k{+}1)\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$\\[-1pt]\scriptsize (preserves input weight regime)};

\node[hyb, minimum width=2.45cm, minimum height=0.80cm] (rlinz) at (10.7, 2.35) {$w\text{-}\mathrm{Res}(\mathrm{lin}_{\Z})$\\[-1pt]\scriptsize (width $w$)};

\node[hyb] (rlinfp) at (0.0, 0.0) {$(4p{+}5)\text{-}\mathrm{Res}(\mathrm{lin}_{\F_p})$\\[-1pt]\scriptsize (syntactic, prime $p$)};
\node[alg] (nspcr) at (6.4, 0.0) {$\mathrm{NS}/\F,\;\mathrm{PCR}/\F$\\[-1pt]\scriptsize (every field $\F$)};
\node[geom, minimum width=3.75cm] (cpsp) at (15.0, 0.0) {$\mathrm{CP},\;\mathrm{SC},\;\mathrm{GMI},\;\mathrm{MIR},\;\mathrm{SP}^*$\\[-1pt]\scriptsize (semantic / unary $\mathrm{SP}^*$; $\mathrm{Cross}, \mathrm{Simp}_k$)};

\node[hyb] (rlinf) at (6.4, -3.15) {Semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$\\[-1pt]\scriptsize (arbitrary DAG, every char.)};

\draw[okgreen!75!black, thick, dotted] (rescp.east) -- node[lbl, above=2pt] {both $O_p(n^2)$\\on $\mathrm{Tseitin}_p$} (rescp2.west);

\draw[sim] (rlinz.north east) -- node[lbl, pos=0.48, left=4pt] {Thm.~\ref{thm:rescp-tseitin}(b)\\$O(2^w S)$, no var.-coeff.\ growth} (nfcp.south west);
\draw[sim] (cpsp.north) -- node[lbl, right=4pt] {Thm.~\ref{thm:rescp-tseitin}(b): $\mathrm{SC},\mathrm{Cross},\mathrm{Simp}_k$\\$O(kS(m{+}S))$, $0$-mult.\ blowup} (nfcp.south);

\draw[beat] (rescp.south east) -- node[lbl, sloped, pos=0.50, above=2pt] {Thm.~\ref{thm:rescp-tseitin}(a): $\mathrm{Tseitin}_2$} node[lbl, sloped, pos=0.50, below=2pt] {$O(n^2)$ vs.\ $2^{\Omega(n)}$ ($\Q$, odd $q$)\\\& $\Omega(n)$ $\mathrm{SoS}$ deg} (nspcr.north west);

\draw[sep] (nspcr.east) -- node[lbl, above=4pt] {Thm.~\ref{thm:flow-lifting}(b,c): $\perp_{\exp}$ ($\forall\F$)} node[lbl, below=4pt] {$\mathrm{Flow}_0{\circ}\mathrm{IND}_m$\\[-1pt]vs.\ $G\text{-}\mathrm{FPHP}$} (cpsp.west);

\draw[beat] (nspcr.south) -- node[lbl, right=4pt] {Thm.~\ref{thm:hall-width}(b): $\mathrm{Flow}_0{\circ}\mathrm{MAJ}_3$\\$O(n)$ lines ($\mathrm{NS}/\mathrm{PCR}/\mathrm{SoS}$) vs.\ $\min(\mathrm{char}(\F){-}1,\Omega(\sqrt{n}))$} (rlinf.north);
\draw[beat] (cpsp.south) to[out=-128, in=8] node[lbl, pos=0.48, below right=3pt] {Thm.~\ref{thm:hall-width}(b): $H\text{-}\mathrm{WPHP}{\circ}G_{10}$\\$O(n)$ $\mathrm{CP}^*$ vs.\ $\min(\mathrm{char}(\F){-}1,\Omega(\sqrt{n}))$} (rlinf.east);
\draw[beat] (rlinfp.south) to[out=-55, in=172] node[lbl, pos=0.52, below left=6pt, xshift=-4pt] {Thm.~\ref{thm:hall-width}(b): $\mathrm{Tseitin}_p^{\mathrm{bool}}{\circ}G^{(p)}$\\$O_p(n)$ lines vs.\ char~$0$ \&\\$\min(q{-}1,\Omega(\sqrt{n}))$ ($q \neq p$)} (rlinf.west);

\end{tikzpicture}%
}
\caption{Directed map of the bounded-blowup compilers and exponential/width separations established in Sections~\ref{sec:geom-alg} and~\ref{sec:hall-width}. Node families are distinguished by shade and border style: geometric systems (light green, solid border), algebraic systems (medium blue, dashed border), and linear-equation resolution systems (deeper lavender, double border). Solid green arrows denote explicit polynomial-size compilers (no variable-coefficient growth from $w\text{-}\mathrm{Res}(\mathrm{lin}_{\Z})$, and zero multiplier-magnitude blowup from $\mathrm{SC}, \mathrm{Cross}, \mathrm{Simp}_k$; Theorem~\ref{thm:rescp-tseitin}(b)); solid blue arrows denote exponential size, linear $\mathrm{SoS}$ degree, or characteristic-capped $\Omega(\sqrt{n})$ width separations on explicit Boolean CNFs (Theorems~\ref{thm:rescp-tseitin}(a) and~\ref{thm:hall-width}(b)); the dashed red double arrow denotes unconditional all-field bidirectional exponential/superpolynomial incomparability on Boolean CNFs (Theorem~\ref{thm:flow-lifting}(b,c)).}
\label{fig:separation-map}
\end{figure}

\section{Universal Hall-Chain Width Lifting for Semantic \texorpdfstring{$w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$}{w-Res(lin\_F)}}\label{sec:hall-width}

Fix any field $\F$ of characteristic $p \in \{2, 3, 5, \dots, +\infty\}$ (setting $p := +\infty$ when $\operatorname{char}(\F) = 0$, e.g.\ $\Q, \R, \C$, subsuming $\Z$). Prior width lower bounds for $\mathrm{Res}(\mathrm{lin})$ over $\F_2$ relied either on compiling width-$w$ $\mathrm{Res}(\oplus)$ into degree-$w$ $\mathrm{PC}/\F_2$~\cite{GK18,IS20} or on direct $\F_2$-rank analysis on the bit pigeonhole principle~\cite{EGI25} (see also~\cite{BI25} for bounded-depth $\mathrm{Res}(\oplus)$). Over characteristic~$0$ and general finite fields $\F_p$, however, lower bounds do not follow from $\mathrm{PC}$ degree~\cite{PT21}, and prior DAG lower bounds held only for non-CNF exponential-coefficient formulas~\cite{PT21,Part22} or tree-like bounded-line-pool models~\cite{dREGR26}. Here we establish a universal \emph{DAG-like semantic} width-lifting theorem working uniformly across every field characteristic, together with explicit Boolean CNF separations against cutting-plane, algebraic, and cross-characteristic systems.

An \emph{$r$-premise sound semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ refutation} ($r \ge 2$) of a Boolean CNF $\Phi$ is a finite DAG ending in $\bot$ whose leaves are input clauses of $\Phi$, whose every derived line $C$ is a disjunction of $\le w$ arbitrary-coefficient affine linear equations $L(\mathbf{x}) = \mathbf{a}^\top \mathbf{x} - c = 0$ over $\F$, and whose every derived line follows semantically over $\{0, 1\}^{N_{\mathrm{var}}}$ from at most $r$ earlier lines. For a block-structured assignment $\mathbf{y} = (\mathbf{y}^{(1)}, \dots, \mathbf{y}^{(N)}) \in (\{0, 1\}^L)^N$, the \emph{block support} of $L(\mathbf{y}) = \sum_{u=1}^N \mathbf{a}^{(u)\top}\mathbf{y}^{(u)} - c$ is $\supp^{\mathrm{blk}}(L) := \{u \in [N] : \mathbf{a}^{(u)} \neq \mathbf{0}\}$. Call a partial Boolean gadget $G : \{0, 1\}^L \to \{0, 1, \bot\}$ with disjoint nonempty fibers $\mathcal{F}_0, \mathcal{F}_1$ an \emph{$\F$-active-pair gadget} if for both $b \in \{0, 1\}$ and every $\mathbf{a} \in \F^L \setminus \{\mathbf{0}\}$, there exist $\mathbf{u}, \mathbf{v} \in \mathcal{F}_b$ with $\mathbf{a}^\top \mathbf{u} \neq \mathbf{a}^\top \mathbf{v}$ in $\F$. For a base $w_0$-CNF $F$ on $N$ variables and a partial gadget $G$, the lifted CNF $F \circ G$ includes both the lifted clauses of $F$ and the local \emph{domain clauses} forbidding $\mathbf{y}^{(u)} \notin \mathcal{F}_0 \cup \mathcal{F}_1$ for every block $u \in [N]$. Examples:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item $\mathrm{MAJ}_3$ ($L = 3$) and the band-exclusion gadget $G_{2D_0 + 2}$ ($\mathcal{F}_0 = \{|\mathbf{y}| \le 1\}$, $\mathcal{F}_1 = \{|\mathbf{y}| \ge 2D_0 + 1\}$ in $\{0, 1\}^{2D_0 + 2}$; e.g.\ $G_{10}$ at $D_0 = 4$) are $\F$-active-pair over \emph{every} field $\F$;
  \item For every prime $p \ge 2$, the \emph{mod-$p$-linear gadget} $G^{(p)} : \{0, 1\}^{p+1} \to \{0, 1, \bot\}$ with $\mathcal{F}_0^{(p)} := \{\mathbf{0}\} \cup \{\mathbf{1} - \mathbf{e}_j\}$ and $\mathcal{F}_1^{(p)} := \{\mathbf{1}\} \cup \{\mathbf{e}_j\}$ satisfies $G^{(p)}(\mathbf{y}) = \sum_{j=1}^{p+1} y_j \bmod p$ on $\mathcal{F}_0^{(p)} \cup \mathcal{F}_1^{(p)}$ and is $\F$-active-pair over every field $\F$ with $\operatorname{char}(\F) \neq p$ (if $\mathbf{a}^\top \mathbf{u}$ is constant on $\mathcal{F}_0^{(p)}$ or $\mathcal{F}_1^{(p)}$, then $a_1 = \dots = a_{p+1}$ and $p a_1 = 0 \implies \mathbf{a} = \mathbf{0}$).
\end{itemize}

\begin{lemma}[Field sumset growth and Hall-disjoint private-chain anti-concentration]\label{lem:hall-chain}
Let $\F$ have characteristic $p \in \{2, 3, 5, \dots, +\infty\}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
  \item For any finite nonempty $A \subset \F$ with $|A| < p$ and any $d \in \F^\times$, $|A + \{0, d\}| \ge |A| + 1$.
  \item Let $G$ be an $\F$-active-pair gadget, $P \subseteq [N]$, $\tilde{z} \in \{0, 1\}^N$, $\mathbf{y}|_P \in \prod_{u \in P} \mathcal{F}_{\tilde{z}_u}$, and $L_1, \dots, L_m$ affine equations over $\F$ with $1 \le m < p$. If $|(\bigcup_{i \in I} \operatorname{supp}^{\mathrm{blk}}(L_i)) \setminus P| \ge m|I|$ for every nonempty $I \subseteq [m]$, then there exists $\mathbf{y} = (\mathbf{y}|_P, \mathbf{y}^*)$ ($\mathbf{y}^* \in \prod_{u \notin P} \mathcal{F}_{\tilde{z}_u}$) with $L_i(\mathbf{y}) \neq 0$ for all $i \in [m]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $A + \{0, d\} = A$, picking $a \in A$ yields distinct $a + kd \in A$ for all $0 \le k < p$ (or all $k \ge 0$ when $p = \infty$), contradicting $|A| < p$.

(b) Replicating each $i \in [m]$ into $m$ left copies connected to $\operatorname{supp}^{\mathrm{blk}}(L_i) \setminus P$, Hall's theorem gives pairwise disjoint block sets $B_1, \dots, B_m \subseteq [N] \setminus P$ with $B_i \subseteq \operatorname{supp}^{\mathrm{blk}}(L_i)$ and $|B_i| = m$. Fix blocks outside $P \cup \bigsqcup_i B_i$ arbitrarily. On each $B_i = \{b_{i, 1}, \dots, b_{i, m}\}$, pick active pairs $\{\mathbf{u}_{i, s}, \mathbf{v}_{i, s}\} \subseteq \mathcal{F}_{\tilde{z}_{b_{i, s}}}$ with $d_{i, s} := (\mathbf{a}_i^{(b_{i, s})})^\top(\mathbf{v}_{i, s} - \mathbf{u}_{i, s}) \in \F^\times$. Initializing $A_0 := \{0\}$, Part~(a) gives $A_s := A_{s-1} + \{0, d_{i, s}\}$ with $|A_s| \ge \min(p, |A_{s-1}| + 1)$, so $|A_m| \ge \min(p, m + 1) = m + 1$. Choose $m + 1$ configurations $\mathbf{c}_i(0), \dots, \mathbf{c}_i(m)$ on $B_i$ attaining $m + 1$ distinct values of $\sum_{u \in B_i} \mathbf{a}_i^{(u)\top}\mathbf{y}^{(u)}$ and sample $(t_1, \dots, t_m) \sim \mathrm{Unif}(\{0, \dots, m\}^m)$ independently: conditioned on $(t_j)_{j \neq i}$, $L_i(\mathbf{y})$ vanishes for at most one choice of $t_i$ (probability $\le \frac{1}{m + 1}$), so by the union bound $\Pr[\exists i : L_i(\mathbf{y}) = 0] \le \frac{m}{m + 1} < 1$.
\end{proof}

\begin{theorem}[Universal $\Omega(\min(p - 1, \sqrt{D}))$ width lifting and cross-characteristic separations]\label{thm:hall-width}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Universal width lifting over every field $\F$:} Let $F$ be an unsatisfiable $w_0$-CNF admitting an Atserias--Dalmau $D$-extendable family $\mathcal{H}$, let $\F$ be a field of characteristic $p \in \{2, 3, \dots, +\infty\}$, let $G$ be an $\F$-active-pair gadget, and let $r \ge 2$ with $D \ge r w_0$. Every $r$-premise sound semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ refutation of $F \circ G$ (of arbitrary DAG size and arbitrary coefficients) requires
  \[
    w \;>\; \min\!\left(p - 1,\;\; \sqrt{\frac{D - r w_0}{r + 1}}\right).
  \]
  \item \emph{Separations against cutting-plane, algebraic, and cross-characteristic systems:}
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item On the lifted Weak Pigeonhole Principle ($\mathrm{WPHP}$) CNF $\Phi_{\mathrm{wphp}} := H\text{-}\mathrm{WPHP}^{2n}_n \circ G_{10}$ (for a simple $(4, 8)$-regular $(r_0, 2)$-expander $H$ with $W_{\mathrm{Res}} = \Omega(n)$, or explicitly via a $(D_0, 2D_0)$-regular lossless expander~\cite{CRVW02} paired with $G_{2D_0 + 2}$), unary $\mathrm{CP}^*$ refutes in $O(n)$ lines and $O(1)$ max variable coefficient, whereas binary semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ requires $w = \Omega(\sqrt{n})$ (and $w > \min(p - 1, \Omega(\sqrt{n}))$ over $\F_p$).
    \item On $\Phi_{\mathrm{flow}, 3} := \mathrm{Flow}_0(\vec{G}, s) \circ \mathrm{MAJ}_3$ ($\vec{G}$ an Eulerian orientation of a $4$-regular $\alpha$-expander $H$, $D = \lceil \frac{\alpha n}{8} \rceil - 2$), static $\mathrm{NS}/\F$ (every field $\F$) and $\mathrm{SoS}$ refute in $O(n)$ total monomials and degree $\le 12$, while dynamic $\mathrm{PCR}/\F$ refutes in $O(n)$ lines and $O(n\log n)$ total monomials at degree $\le 12$; by contrast, binary semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ requires $w = \Omega(\sqrt{n})$ (and $w > \min(p - 1, \Omega(\sqrt{n}))$ over $\F_p$).
    \item For every prime $p \ge 2$, let $\mathrm{Tseitin}_p^{\mathrm{bool}}(\vec{G}, s)$ denote the width-$4$ CNF encoding $\sum_{a \in \delta^+(v)} z_a - \sum_{a \in \delta^-(v)} z_a \equiv \mathbf{1}[v = s] \pmod p$ over $\{0, 1\}^A$ on the $(2, 2)$-regular Eulerian directed expander $\vec{G}$. On $\Phi_p := \mathrm{Tseitin}_p^{\mathrm{bool}}(\vec{G}, s) \circ G^{(p)}$, syntactic $(4p + 5)\text{-}\mathrm{Res}(\mathrm{lin}_{\F_p})$ refutes in $O_p(n)$ lines, static $\mathrm{NS}/\F_p$ in $O_p(n)$ total monomials, and dynamic $\mathrm{PCR}/\F_p$ in $O_p(n)$ lines and $O_p(n\log n)$ total monomials (degree $\le 4(p + 1)$), whereas binary semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ requires $w = \Omega(\sqrt{n})$ in characteristic~$0$ and $w > \min(q - 1, \Omega(\sqrt{n}))$ in every prime characteristic $q \neq p$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Suppose for contradiction a refutation $\Pi$ has derived clause width $w$ obeying $w \le p - 1$ and $(r + 1)w^2 + r w_0 \le D$. If $w = 0$, $\bot$ follows from $\le r$ axioms touching $\le r w_0 \le D$ blocks, contradicted via $\mathcal{H}$. Assume $w \ge 1$. For any finite set $\mathcal{L}$ of linear equations over $\F$ and $Q \subseteq [N]$, define the submodular potential $\Phi_{\mathcal{L}}(Q) := |Q| - w\cdot N_{\mathcal{L}}(Q)$ where $N_{\mathcal{L}}(Q) := |\{L \in \mathcal{L} : \operatorname{supp}^{\mathrm{blk}}(L) \subseteq Q\}|$. Maintain top-down from $\bot$ the invariant $\mathcal{I}_{\mathrm{Hall}}(C, P, \rho, \mathbf{y}|_P)$ on derived lines $C$: (i) $|P| \le w^2$, $\rho : P \to \{0, 1\} \in \mathcal{H}$, $\mathbf{y}|_P \in \prod_{u \in P} \mathcal{F}_{\rho(u)}$; (ii) every $L \in C$ with $\operatorname{supp}^{\mathrm{blk}}(L) \subseteq P$ satisfies $L(\mathbf{y}|_P) \neq 0$; (iii) every nonempty $I \subseteq C^{\mathrm{rem}} := \{L \in C : \operatorname{supp}^{\mathrm{blk}}(L) \not\subseteq P\}$ obeys $|\bigcup_{L \in I} \operatorname{supp}^{\mathrm{blk}}(L) \setminus P| \ge w|I|$.

At step $C_1 \land \dots \land C_r \models C$: set $P_0 := P \cup \bigcup_{C_i\text{ axiom}} \operatorname{supp}^{\mathrm{blk}}(C_i)$ ($|P_0| \le w^2 + r w_0$) and $\mathcal{L}_{\mathrm{der}} := \bigcup_{C_i\text{ derived}} C_i$ ($|\mathcal{L}_{\mathrm{der}}| \le r w$). Let $P_{\mathrm{tmp}}$ be an inclusion-maximal minimizer of $\Phi_{\mathcal{L}_{\mathrm{der}}}(Q)$ over $Q \supseteq P_0$; then $|P_{\mathrm{tmp}}| \le |P_0| + w(r w) = (r + 1)w^2 + r w_0 \le D$. Extend $\rho$ to $\rho_{\mathrm{tmp}} \in \mathcal{H}$ on $P_{\mathrm{tmp}}$ and arbitrarily to $\tilde{z} \in \{0, 1\}^N$. If $C^{\mathrm{rem}} = \emptyset$, pick any $\mathbf{y}^* \in \prod_{u \notin P} \mathcal{F}_{\tilde{z}_u}$; otherwise apply Lemma~\ref{lem:hall-chain}(b) to $C^{\mathrm{rem}}$ ($1 \le |C^{\mathrm{rem}}| \le w \le p - 1$) to obtain $\mathbf{y} = (\mathbf{y}|_P, \mathbf{y}^*)$ realizing $\rho_{\mathrm{tmp}}$ on $P_{\mathrm{tmp}}$ (hence satisfying all lifted and domain axioms touched by $P_0$) that falsifies $C$, and therefore falsifies some derived premise $C'$. Let $P_{\mathrm{new}}$ be an inclusion-maximal minimizer of $\Phi_{C'}(Q)$ over all $Q \subseteq [N]$; then $|P_{\mathrm{new}}| \le w(N_{C'}(P_{\mathrm{new}}) - N_{C'}(\emptyset)) \le w^2$. Moreover $P_{\mathrm{new}} \subseteq P_{\mathrm{tmp}}$: if $A := P_{\mathrm{new}} \not\subseteq B := P_{\mathrm{tmp}}$, letting $K := \{L' \in C' : \operatorname{supp}^{\mathrm{blk}}(L') \subseteq A, \not\subseteq B\}$, inclusion-maximality of $B$ gives $0 < \Phi_{\mathcal{L}_{\mathrm{der}}}(A \cup B) - \Phi_{\mathcal{L}_{\mathrm{der}}}(B) \le |A \setminus B| - w|K|$, while minimality of $A$ gives $0 \ge \Phi_{C'}(A) - \Phi_{C'}(A \cap B) = |A \setminus B| - w|K|$, a contradiction. Strict inclusion-maximality of $P_{\mathrm{new}}$ also gives $|\bigcup_{L' \in I}\operatorname{supp}^{\mathrm{blk}}(L') \setminus P_{\mathrm{new}}| > w|I|$ for all nonempty $I \subseteq C'^{\mathrm{rem}}$. Restricting $\rho_{\mathrm{new}} := \rho_{\mathrm{tmp}}|_{P_{\mathrm{new}}} \in \mathcal{H}$ restores $\mathcal{I}_{\mathrm{Hall}}$ at $C'$, contradicting finiteness of the DAG.

(b) For $\Phi_{\mathrm{wphp}}$: a simple $(4, 8)$-regular $(r_0, 2)$-expander $H$ with $r_0 = \lfloor 10^{-3}n \rfloor$ exists by standard configuration-model counting (with asymptotic simplicity via~\cite{McK81}; an explicit constant-degree $(D_0, 2D_0)$-regular lossless expander exists via~\cite{CRVW02}, paired with $G_{2D_0 + 2}$). By Hall's theorem on the bipartite expander, the standard maximal-deficiency matching family $\mathcal{H}$ gives $D = \lfloor r_0 / 6 \rfloor = \Omega(n)$ (every set of $\le r_0$ pigeons expands by $\ge 2$, ensuring every partial matching strategy on $\le D$ edges extends without Hall obstruction). By the domain clauses of $G_{10}$, each pigeon $u$ has at least one incident edge in $\mathcal{F}_1$, obeying $\sum_{e \ni u} S_e \ge 9$ ($S_e := \sum_{j=1}^{10} y^{(e)}_j$), while each hole $v$ has at most one incident edge in $\mathcal{F}_1$ and at least seven in $\mathcal{F}_0$, obeying $\sum_{e \ni v} S_e \le 10 + 7\cdot 1 = 17$; since each vertex constraint touches only $O(1)$ variables, implicational completeness of unary $\mathrm{CP}^*$ on $O(1)$ variables gives constant-size local $\mathrm{CP}^*$ derivations per vertex that sum to $18n \le \sum S_e \le 17n$, refuting in $O(n)$ lines. For $\Phi_{\mathrm{flow}, 3}$: $\mathrm{MAJ}_3(y_1, y_2, y_3) = y_1 y_2 + y_1 y_3 + y_2 y_3 - 2 y_1 y_2 y_3$ over $\Z$, so local degree-$12$ $\Z$-multilinear interpolation per vertex sums to $-1 = 0$ in $O(n)$ total monomials in static $\mathrm{NS}/\F$ and $\mathrm{SoS}$ over every field $\F$ (and in $O(n)$ lines and $O(n\log n)$ total monomials in dynamic $\mathrm{PCR}/\F$ via balanced binary-tree summation across vertices, matching Theorem~\ref{thm:flow-lifting}(b)), while Eulerianity of $\vec{G}$ gives $|\delta^+_{\vec{G}}(S)| = |\delta^-_{\vec{G}}(S)| = \frac{1}{2}|\delta_H(S)| \ge \frac{\alpha}{2}|S|$, yielding $D = \lceil \frac{\alpha n}{8} \rceil - 2$ for $n > 40 / \alpha$ by the same residual-cut argument as Theorem~\ref{thm:flow-lifting}(a) (now with vertex degree~$4$ and effective expansion $\alpha/2$). For $\Phi_p$: the same $D$-extendable family $\mathcal{H}$ for $\mathrm{Flow}_0(\vec{G}, s)$ satisfies every mod-$p$ vertex constraint, so Part~(a) gives the lower bounds whenever $\operatorname{char}(\F) \neq p$; over $\F_p$, every satisfying assignment $\vec{\gamma} \in \{0, 1\}^{4(p+1)}$ of $L_v(\mathbf{y}_v) = 0$ obeys $L_v(\mathbf{y}_v) = \sum c_r(y_r - \gamma_r)$, yielding the width-$(4p + 5)$ clause $(L_v(\mathbf{y}_v) = 0) \lor \bigvee_{r=1}^{4(p+1)}(y_r = 1 - \gamma_r)$, so exhaustive truth-table resolution on the $4(p + 1)$ incident variables of each vertex (combining with the falsified-assignment and domain clauses of $G^{(p)}$) derives $(L_v(\mathbf{y}_v) = 0)$ in width $4p + 5$ and $O_p(1)$ lines, summing across $v \in V$ to $(-1 = 0) \vdash \bot$ in $O_p(n)$ lines (and analogously yielding $O_p(n)$ total monomials in static $\mathrm{NS}/\F_p$ and $O_p(n)$ lines / $O_p(n\log n)$ total monomials in dynamic $\mathrm{PCR}/\F_p$ via balanced binary-tree summation).
\end{proof}

\section{Exact Integer Eisenstein Cliffs and the Boolean Lebesgue Barrier}\label{sec:eisenstein}

Classical irrational-slope cutting-plane constructions~\cite{Chv73,CKS90,DT20,FGI+21} show that restricting cut coefficients can dramatically inflate cutting-plane rank, while in fixed dimension~$d$, Bhardwaj and Narayanan~\cite{BN26} recently proved that unrestricted binary split cuts always admit polynomial-length refutations of any bounded rational integer-empty polyhedron (rational polytope; cf.~\cite{CCT87,Dash10}). Conversely, Hirsch and Kojevnikov~\cite{HK06} highlighted that separating binary from unary cutting-plane systems on Boolean CNFs remains elusive. Here we isolate the exact geometric obstruction on $[0, 1]^N$ and construct explicit full-dimensional exact integer-coefficient polytopes in every fixed dimension $d \ge 2$ exhibiting a literal $1$-versus-$2^{\Omega(L_{\mathrm{LP}}/d)}$ binary-versus-bounded-coefficient cliff even against real-semantic $\mathrm{Res}(\mathrm{SoS})$ and $k$-branch $\mathrm{Cross}_k$, paired with tight matching upper and lower bounds (illustrated in Figure~\ref{fig:eisenstein-slabs} and summarized alongside Sections~\ref{sec:geom-alg}--\ref{sec:hall-width} in Table~\ref{tab:proof-map}).

A \emph{real-semantic $\mathrm{Res}(\mathrm{SoS}) / \mathrm{Res}(\mathrm{CP})$ refutation} of a polytope $P \subseteq \R^d$ with max integrality coefficient $M$ is a DAG of disjunctions of arbitrary real predicates ending in $\bot$, charging \emph{zero} for any real-sound deduction $C_1 \land \dots \land C_r \models_{\R^d} C_{\mathrm{new}}$ (subsuming arbitrary-degree $\mathrm{SoS}$ over $\R^d$) and charging $1$ unit for each $M$-bounded integrality step (split axiom, $\mathrm{DIV}\,q$, or split-case elimination with $\|\mathbf{a}\|_\infty \le M$). Similarly, \emph{split-normal $M$-bounded $\mathrm{CG}/\mathrm{SC}/\mathrm{GMI}/\mathrm{MIR}$} restricts every integer split disjunction normal $\mathbf{a} \in \Z^d$ to $\|\mathbf{a}\|_\infty \le M$ while leaving LP Farkas multipliers unrestricted real numbers (for $\mathrm{CG}$, the split normal coincides with the derived cut normal). For any dimension $d \ge 2$ and integer length $K \ge 1$, put $\alpha := 2^{1/d}$, $\mathbf{v} := (1, \alpha, \dots, \alpha^{d-1})^\top$, odd modulus $Q := 2\lceil \frac{1}{2}(2d)^d K^2 \rceil + 1$, $q_0 := Q$, $q_1 \in \{\lfloor Q\alpha \rfloor, \lfloor Q\alpha \rfloor + 1\}$ even (so $Q - q_1 = 2m_0 + 1$ is odd), $q_r := \lfloor Q \alpha^r \rfloor$ ($2 \le r \le d - 1$), and $\tilde{\mathbf{v}} := \frac{1}{Q}(q_0, \dots, q_{d-1})^\top$. Define the $2d$-facet full-dimensional exact integer-coefficient \emph{Eisenstein polytope}
\begin{equation}\label{eq:Pint-def}
  \begin{split}
    P_{\mathrm{int}}(d, K) \;:=\; \Bigl\{\,\mathbf{x} \in \R^d \;:\;\;
    &1 \le 2x_1 \le 2K + 1, \\
    &-1 \le 4Q x_r - 4 q_{r-1} x_1 - 2(Q - q_{r-1}) \le +1 \;\; (\forall\, r = 2, \dots, d)\,\Bigr\},
  \end{split}
\end{equation}
of LP bit-length $L_{\mathrm{LP}} = \Theta(d\log Q) = \Theta(d^2 \log d + d\log K)$.

\begin{theorem}[Boolean Lebesgue barrier and exact integer Eisenstein $1$-vs.-$2^{\Omega(L_{\mathrm{LP}}/d)}$ cliff]\label{thm:eisenstein}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Exact Boolean Lebesgue-measure barrier:} For \emph{every} $0$--$1$ polytope $P \subseteq [0, 1]^N$ of affine dimension $d = \dim(\operatorname{aff}(P)) \ge 1$, there exists $j \in [N]$ such that the single unit-coefficient slab $I_j := \{\mathbf{x} \in P : 0 < x_j < 1\}$ satisfies $\mu_d(P \setminus I_j) = 0$. Hence no Lebesgue-measure subadditivity argument can yield a lower bound $> 1$ on any Boolean $0$--$1$ polytope or CNF.
  \item \emph{Exact integer-coefficient full-dimensional Eisenstein cliff:} For every $d \ge 2$ and $K \ge 1$, $P_{\mathrm{int}}(d, K) \subset (0, 2K + 1)^d$ has positive volume $\mu_d(P_{\mathrm{int}}(d, K)) = K (2Q)^{-(d-1)} > 0$ and $P_{\mathrm{int}}(d, K) \cap \Z^d = \emptyset$, and satisfies:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item \emph{$1$-round binary refutation:} Unrestricted binary $\mathrm{CG}, \mathrm{CP}, \mathrm{SC}, \mathrm{GMI}, \mathrm{MIR}, \mathrm{SP}$ all refute $P_{\mathrm{int}}(d, K)$ in literally $1$ round/cut (normal $\mathbf{a}_{\mathrm{bin}} = (-q_1, Q, 0, \dots, 0)^\top$).
    \item \emph{$M$-bounded real-semantic $\mathrm{Res}(\mathrm{SoS}) / \mathrm{Cross}_k$ lower bound:} For every $1 \le M \le K^{1/(d-1)}$ and $k \ge 1$, every $M$-bounded real-semantic $\mathrm{Res}(\mathrm{SoS})/\mathrm{Res}(\mathrm{CP})/\mathrm{SP}/\mathrm{SC}$ refutation requires $> \frac{K}{2(2dM)^{d-1}}$ integrality steps (and $> \frac{K}{2k(2dM)^{d-1}}$ $k$-branch $\mathrm{Cross}_k$ steps). Whenever $K \ge (2dM)^{2d}$ (and for any fixed $k \ge 1$ in $\mathrm{Cross}_k$), $L_{\mathrm{LP}} = \Theta(d\log K)$ and this yields a literal $1$-versus-$2^{\Omega(L_{\mathrm{LP}}/d)}$ cliff.
    \item \emph{Exact tightness and exponential $\mathrm{SP}$-depth vs.\ $\mathrm{SC}$-rank separation:} For every $1 \le M \le K^{1/(d-1)}$, $M$-bounded $\mathrm{SP}$ refutes $P_{\mathrm{int}}(d, K)$ in matching size $O_d(K / M^{d-1})$ and depth $O(d\log d + \log K)$, whereas split-normal $M$-bounded $\mathrm{CG}/\mathrm{SC}/\mathrm{GMI}/\mathrm{MIR}$ requires exact rank $\Theta_d(K / M^{d-1})$ (both matching upper and lower bounds).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $d \ge 1$, pick distinct $\mathbf{p} \neq \mathbf{q} \in P$ differing at coordinate $j \in [N]$. Neither hyperplane $H_0 = \{x_j = 0\}$ nor $H_1 = \{x_j = 1\}$ contains $\operatorname{aff}(P)$, so both intersections $P \cap H_0$ and $P \cap H_1$ have affine dimension $\le d - 1$ and $\mu_d$-measure $0$; since $P \setminus I_j = (P \cap H_0) \cup (P \cap H_1)$, $\mu_d(P \setminus I_j) = 0$.

(b) Setting $t := x_1 - \tfrac{1}{2} \in [0, K]$ and $\delta_r := x_r - (\tfrac{1}{2} + t\tilde{v}_r) \in [-\frac{1}{4Q}, \frac{1}{4Q}]$ ($r \ge 2$) is a unit-determinant shear bijection from $[0, K] \times [-\frac{1}{4Q}, \frac{1}{4Q}]^{d-1}$ onto $P_{\mathrm{int}}(d, K)$, giving $\mu_d = K(2Q)^{-(d-1)} > 0$. At $r = 2$, dividing by~$4$ yields $m_0 + \frac{1}{4} \le Q x_2 - q_1 x_1 \le m_0 + \frac{3}{4}$, which rounds in $1$ binary $\mathrm{CG}/\mathrm{CP}/\mathrm{SC}/\mathrm{SP}$ round to $Q x_2 - q_1 x_1 \ge m_0 + 1$ and $\le m_0$, deriving $0 \ge 1$ (and $P_{\mathrm{int}}(d, K) \cap \Z^d = \emptyset$).

For the lower bound: for any $\mathbf{a} \in [-M, M]^d \setminus \{\mathbf{0}\}$, $X^d - 2$ is irreducible over $\Q$ by Eisenstein's criterion at~$2$, so $\gamma := \mathbf{a}^\top \mathbf{v} = \sum_{j=0}^{d-1} a_{j+1} \alpha^j \in \Z[\alpha] \setminus \{0\}$ has $|N_{\Q(\alpha)/\Q}(\gamma)| \ge 1$. Each conjugate $\gamma^{(s)}$ ($1 \le s \le d - 1$) obeys $|\gamma^{(s)}| \le M\sum_{j=0}^{d-1} 2^{j/d} < 2dM$, forcing $|\mathbf{a}^\top \mathbf{v}| > (2dM)^{-(d-1)}$. Since $M \le K^{1/(d-1)}$ implies $(2dM)^d \le (2d)^d K^2 < Q$, we have $|\mathbf{a}^\top(\tilde{\mathbf{v}} - \mathbf{v})| \le \frac{dM}{Q} < \frac{1}{2(2dM)^{d-1}}$, whence $|\mathbf{a}^\top \tilde{\mathbf{v}}| > \frac{1}{2(2dM)^{d-1}}$. Along the core segment $\mathbf{x}(t) := (\tfrac{1}{2}, \dots, \tfrac{1}{2})^\top + t\tilde{\mathbf{v}} \in P_{\mathrm{int}}(d, K)$ ($t \in [0, K]$), every real-sound deduction satisfies $\operatorname{False}(C_{\mathrm{new}}) \subseteq \bigcup_i \operatorname{False}(C_i)$, while each $M$-bounded integrality step (including $\mathrm{DIV}\,q$ with $q \nmid b$, whose falsified half-open slab $\{b/q \le \mathbf{a}^\top \mathbf{x} < \lceil b/q \rceil\}$ lies inside the open unit slab $\{\lceil b/q \rceil - 1 < \mathbf{a}^\top \mathbf{x} < \lceil b/q \rceil\}$) introduces an open interval of $t$ of length $\le |\mathbf{a}^\top \tilde{\mathbf{v}}|^{-1} < 2(2dM)^{d-1}$ (at most $k$ intervals for $\mathrm{Cross}_k$). Covering $[0, K]$ directly by these open intervals (no measurability needed for arbitrary real predicates) forces $> \frac{K}{2(2dM)^{d-1}}$ integrality steps; for simultaneous split-normal $M$-bounded $\mathrm{SC}/\mathrm{CG}/\mathrm{GMI}/\mathrm{MIR}$, any interior open slab has both endpoints inside the surviving core interval $[a_s, b_s]$ and is restored by taking convex hull, so each round trims at most $2(2dM)^{d-1}$ from each end and requires rank $> \frac{K}{4(2dM)^{d-1}}$.

For the matching upper bounds: if $M \ge 2d$, set $M' := \lfloor M/(2d) \rfloor$; by Dirichlet pigeonhole on the $(M' + 1)^{d-1}$ vectors in $\{0, \dots, M'\}^{d-1}$, two distinct vectors have $\sum_{r=2}^d c_r \tilde{v}_r \bmod 1$ within $(M' + 1)^{-(d-1)}$, so their difference $(a^*_2, \dots, a^*_d) \in [-M', M']^{d-1} \setminus \{\mathbf{0}\}$ with $a^*_1 := \operatorname{round}(-\sum_{r=2}^d a^*_r \tilde{v}_r)$ obeys $|a^*_1| \le 2(d - 1)M' + 1 \le M$ and $0 < |\mathbf{a}^{*\top}\tilde{\mathbf{v}}| \le (4d)^{d-1}/M^{d-1}$ (for $M < 2d$, take $\mathbf{a}^* := \mathbf{e}_1$; negate $\mathbf{a}^*$ if needed so $\mathbf{a}^{*\top}\tilde{\mathbf{v}} > 0$). Across $P_{\mathrm{int}}(d, K)$, $|\sum_{r=2}^d a^*_r \delta_r| \le \frac{(d - 1)M}{4Q} < \frac{1}{4}$, so $\mathbf{a}^{*\top} P_{\mathrm{int}}(d, K)$ contains $L_0 \le \lfloor (4d)^{d-1} K / M^{d-1} \rfloor + 2$ integers $\gamma$. Balanced binary $\mathrm{SP}$ search over the $L_0$ integer slices takes depth $\lceil \log_2(L_0 + 1) \rceil = O(d\log d + \log K)$ and size $O(L_0)$ to isolate slices $\mathbf{a}^{*\top}\mathbf{x} = \gamma$. Setting
\[
  t_\gamma \;:=\; \frac{\gamma - \frac{1}{2}\sum_{r=1}^d a^*_r}{\mathbf{a}^{*\top}\tilde{\mathbf{v}}},
  \qquad
  \epsilon_t \;:=\; \frac{(d - 1)M}{4Q\,\mathbf{a}^{*\top}\tilde{\mathbf{v}}} \;<\; \frac{dM}{4(2dM)^d}\cdot 2(2dM)^{d-1} \;=\; \frac{1}{4},
\]
on each slice $t$ lies in $[t_\gamma - \epsilon_t, t_\gamma + \epsilon_t]$ of width $2\epsilon_t < \frac{1}{2}$, so $\le 2$ coordinate splits on $x_1$ and $1$ final split on $x_2$ refute each leaf. For split-normal $M$-bounded $\mathrm{CG}$ rank (where every cut normal satisfies $\|\mathbf{a}\|_\infty \le M$): advancing from $\mathbf{a}^{*\top}\mathbf{x} \ge \gamma$ to $\ge \gamma + 1$ takes at most $4$ rounds: Round~1 (normal $+\mathbf{e}_1$) derives $x_1 \ge z_1 := \lceil t_\gamma + \frac{1}{2} - \epsilon_t \rceil$; if $z_1$ lies in the slice, setting $m_2 := \lfloor \frac{q_1 z_1 + m_0}{Q} \rfloor$, Round~2 (normal $+\mathbf{e}_2$) rounds $Q x_2 \ge q_1 z_1 + m_0 + \frac{1}{4}$ to $x_2 \ge m_2 + 1$; combining with $Q x_2 - q_1 x_1 \le m_0 + \frac{3}{4}$ and $Q(m_2 + 1) \ge q_1 z_1 + m_0 + 1$ yields $q_1 x_1 \ge q_1 z_1 + \frac{1}{4}$, so Round~3 (normal $+\mathbf{e}_1$) derives $x_1 \ge z_1 + 1$ (forcing $t > t_\gamma + \epsilon_t$ since $2\epsilon_t < \frac{1}{2} < 1$); and Round~4 (normal $+\mathbf{a}^*$) derives $\mathbf{a}^{*\top}\mathbf{x} \ge \gamma + 1$, refuting in $\le 4L_0 + 1 = O_d(K / M^{d-1})$ rounds.
\end{proof}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}[xshift=0cm]
    \node[font=\footnotesize\bfseries] at (3.25, 4.95) {(a) Unrestricted Binary Cut: $1$ Round};
    \draw[okgreen!75!black, thick, dashed] (0.30, 0.40) -- (2.865, 4.248);
    \draw[okgreen!75!black, thick, dashed] (0.205, 0.733) -- (2.517, 4.200);
    \draw[fill=okgreenfill, draw=okgreen, very thick]
      (0.443, 0.733) -- (2.533, 3.868) -- (2.533, 4.105) -- (0.443, 0.970) -- cycle;
    \foreach \x in {0,1,2,3,4,5,6}{
      \foreach \y in {0,1,2,3,4}{
        \fill[black!45] (\x*0.95 + 0.30, \y*0.95 + 0.40) circle (1.6pt);
      }
    }
    \node[okgreen!85!black, font=\scriptsize\bfseries, fill=white, inner sep=1.2pt, rounded corners=1pt] (stripLbl) at (0.95, 2.95) {$P_{\mathrm{int}}(2, K)$};
    \draw[-{Stealth[length=1.8mm]}, semithick, okgreen!85!black] (stripLbl.south east) -- (1.44, 2.34);

    \node[okgreen!85!black, font=\scriptsize, align=center, fill=white, draw=okgreen!70, thick, rounded corners=2pt, inner sep=3pt] (boxA) at (5.05, 2.20)
      {\textbf{1 binary slab}\\$Q x_2 - q_1 x_1 \in (m_0, m_0{+}1)$\\covers $100\%$ of strip};
    \draw[-{Stealth[length=2mm]}, thick, okgreen!80!black] (boxA.west) -- (1.82, 2.55);
  \end{scope}

  \draw[black!30, thick] (7.05, 0.2) -- (7.05, 5.15);

  \begin{scope}[xshift=7.45cm]
    \node[font=\footnotesize\bfseries] at (3.30, 4.95) {(b) $M$-Bounded Slabs: $> \frac{K}{2(2dM)^{d-1}}$ Steps};
    \draw[fill=opengreyfill, draw=black!80, very thick]
      (0.443, 0.733) -- (2.533, 3.868) -- (2.533, 4.105) -- (0.443, 0.970) -- cycle;

    \foreach \k in {0, 1, 2, 3}{
      \fill[failredfill, opacity=0.60]
        (0.20, \k*0.95 + 0.54) rectangle (3.45, \k*0.95 + 1.21);
      \fill[pattern=north east lines, pattern color=failred!75!black, opacity=0.75]
        (0.20, \k*0.95 + 0.54) rectangle (3.45, \k*0.95 + 1.21);
      \draw[failred!80!black, semithick] (0.20, \k*0.95 + 0.54) -- (3.45, \k*0.95 + 0.54);
      \draw[failred!80!black, semithick] (0.20, \k*0.95 + 1.21) -- (3.45, \k*0.95 + 1.21);
    }

    \foreach \x in {0,1,2,3,4,5,6}{
      \foreach \y in {0,1,2,3,4}{
        \fill[black!45] (\x*0.95 + 0.30, \y*0.95 + 0.40) circle (1.6pt);
      }
    }

    \node[failred!65!black, font=\scriptsize, align=center, fill=white, draw=failred!80, very thick, rounded corners=2pt, inner sep=3pt] (boxB) at (5.15, 2.35)
      {\textbf{Each $M$-bounded slab}\\kills length\\$\le \frac{1}{|\mathbf{a}^\top \tilde{\mathbf{v}}|} < 2(2dM)^{d-1}$\\(Eisenstein norm)};
    \draw[-{Stealth[length=2mm]}, thick, failred!80!black] (boxB.west) -- (2.15, 2.75);
  \end{scope}
\end{tikzpicture}%
}
\caption{Geometric mechanism of the $1$-versus-$2^{\Omega(L_{\mathrm{LP}}/d)}$ binary-versus-bounded-coefficient cliff on the full-dimensional integer Eisenstein polytope $P_{\mathrm{int}}(d, K)$ (Theorem~\ref{thm:eisenstein}(b), schematic at $d = 2$ illustrated on an integer-empty rational strip). (a)~Because the strip (light green) runs parallel to $(1, q_1/Q) \approx (1, \sqrt{2})$ with odd parity offset and avoids $\Z^2$, a single binary split normal $\mathbf{a}_{\mathrm{bin}} = (-q_1, Q)$ refutes $P_{\mathrm{int}}(2, K)$ in~$1$ round. (b)~By Eisenstein irreducibility of $X^d - 2$, every nonzero $M$-bounded integer normal $\mathbf{a} \in [-M, M]^d$ stays uniformly transverse to $\tilde{\mathbf{v}}$ ($|\mathbf{a}^\top \tilde{\mathbf{v}}| > \frac{1}{2(2dM)^{d-1}}$), so in the separation regime $K \ge (2dM)^{2d}$ every $M$-bounded integrality step (hatched rose slabs) in real-semantic $\mathrm{Res}(\mathrm{SoS})/\mathrm{Res}(\mathrm{CP})/\mathrm{SP}/\mathrm{SC}$ covers only an exponentially small fraction of the core segment.}
\label{fig:eisenstein-slabs}
\end{figure}

\begin{table}[htbp]
\centering
\caption{Key proof-complexity separations proved in Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein} (all Boolean CNF rows are unconditional; integer linear programming (ILP) rows hold on $P_{\mathrm{int}}(d, K)$).}
\label{tab:proof-map}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.45cm}>{\raggedright\arraybackslash}p{4.05cm}>{\raggedright\arraybackslash}p{4.55cm}>{\raggedright\arraybackslash}p{1.95cm}@{}}
\toprule
Systems Compared & Relation & Explicit Witness Formula / Polytope & Reference \\
\midrule
$3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ vs.\ $\mathrm{Res}$, $\mathrm{PCR}/\F_q\,(q\text{ odd})$, $\mathrm{PCR}/\Q$, $\mathrm{SoS}$ & $O(n^2)$ vs.\ $2^{\Omega(n)}$ size ($\mathrm{Res},\mathrm{PCR}$) \& $\Omega(n)$ $\mathrm{SoS}$ deg & $3$-regular expander $\mathrm{Tseitin}_2(G, b)$ & Thm.~\ref{thm:rescp-tseitin}(a) \\
\addlinespace[2pt]
$\mathrm{NS}/\F$, $\mathrm{PCR}/\F$ ($\forall \F$, char $0$ \& $p$) vs.\ $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{SP}^*$ & $\perp_{\exp}$ ($2^{\Omega(n)}$ $\mathrm{CP}/\mathrm{SC}$; $2^{\Omega(\sqrt{n})}$ $\mathrm{SP}^*$) & $\mathrm{Flow}_0(G, s)\circ\mathrm{IND}_m$ vs.\ $G\text{-}\mathrm{FPHP}^{n+1}_n$ & Thm.~\ref{thm:flow-lifting}(b,c) \\
\addlinespace[2pt]
$\mathrm{CP}^*$, $\mathrm{NS}/\F$, $\mathrm{PCR}/\F$, $\mathrm{SoS}$ vs.\ $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ & $O(n)$ lines ($O(n\log n)$ $\mathrm{PCR}$ mon.) vs.\ $\Omega(\min(\operatorname{char}(\F){-}1,\,$ $\sqrt{n}))$ width & $H\text{-}\mathrm{WPHP}^{2n}_n{\circ}G_{10}$ ($\mathrm{CP}^*$); $\mathrm{Flow}_0{\circ}\mathrm{MAJ}_3$ (alg.) & Thm.~\ref{thm:hall-width}(b) \\
\addlinespace[2pt]
$(4p+5)\text{-}\mathrm{Res}(\mathrm{lin}_{\F_p})$ vs.\ $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F_q})$, $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ & $O_p(n)$ lines vs.\ $\Omega(\min(q{-}1,\sqrt{n}))$ width & $\mathrm{Tseitin}_p^{\mathrm{bool}}(\vec{G}, s)\circ G^{(p)}$ ($q \neq p$) & Thm.~\ref{thm:hall-width}(b) \\
\addlinespace[2pt]
Binary $\mathrm{CG}/\mathrm{CP}/\mathrm{SC}/\mathrm{SP}$ vs.\ $M$-bounded $\mathrm{Res}(\mathrm{SoS})/\mathrm{Cross}_k$ & $1$ vs.\ $2^{\Omega(L_{\mathrm{LP}}/d)}$ (fixed $k$, $K \ge (2dM)^{2d}$) & Full-dimensional integer $P_{\mathrm{int}}(d, K)$ ($\forall d \ge 2$) & Thm.~\ref{thm:eisenstein}(b) \\
\addlinespace[2pt]
$M$-bounded $\mathrm{SP}$ depth vs.\ split-normal $\mathrm{CG}/\mathrm{SC}$ rank & $O_d(\log K)$ vs.\ $\Theta_d(K/M^{d-1})$ & Full-dimensional integer $P_{\mathrm{int}}(d, K)$ & Thm.~\ref{thm:eisenstein}(b) \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion}\label{sec:discussion}

The four theorems proved in Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein} sharpen the comparative geography between geometric cutting-plane systems, algebraic refutation systems, and bounded-width linear-equation resolution. The boundaries isolated by these proofs point directly to natural conjectures and open structural questions.

\medskip
\noindent\textbf{Conjecture~5.1 (Binary versus unary geometric separations on Boolean CNFs).}
\emph{Unrestricted binary Cutting Planes ($\mathrm{CP}$) and binary Stabbing Planes ($\mathrm{SP}$) are exponentially stronger than their small-coefficient (unary) counterparts $\mathrm{CP}^*$ and $\mathrm{SP}^*$ on polynomial-size Boolean CNFs.}
Theorem~\ref{thm:eisenstein}(b) already produces a literal $1$-versus-$2^{\Omega(L_{\mathrm{LP}}/d)}$ binary-versus-$M$-bounded cliff on full-dimensional integer polytopes $P_{\mathrm{int}}(d, K)$, whereas Theorem~\ref{thm:eisenstein}(a) proves that any Boolean separation must bypass Lebesgue-measure subadditivity entirely (cf.~\cite{HK06}).

\medskip
\noindent\textbf{Conjecture~5.2 (Linear characteristic-zero semantic width lifting).}
\emph{For every fixed premise arity $r \ge 2$ and base width $w_0$, every $r$-premise DAG-like sound semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ refutation of $F \circ G$ (for an $\R$-active-pair gadget $G$ and an unsatisfiable $w_0$-CNF $F$ admitting an Atserias--Dalmau $D$-extendable family) requires linear semantic width $w = \Omega(D)$, rather than $\Omega(\sqrt{D})$.}
In Theorem~\ref{thm:hall-width}(a), the quadratic $\sqrt{D}$ dependence arises from the $w^2$ block-capture budget of Hall replication in characteristic~$0$; sharpening this to linear width $\Omega(D)$---and proving superpolynomial DAG-size lower bounds for unbounded-width $\mathrm{Res}(\mathrm{lin}_{\Q})$ on Boolean CNFs---would close the main remaining gap in real linear-equation proof complexity.

\medskip
\noindent\textbf{Open Problem~5.3 (Plain width-$2$ unary $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_2$).}
Theorem~\ref{thm:rescp-tseitin}(a) achieves width~$3$ in plain unary $\mathrm{Res}(\mathrm{CP}^*)$ and width~$2$ when augmented with split-case elimination ($\mathrm{CP}^* + \mathrm{SC}^*$) on directed $\mathrm{Tseitin}_p$ and undirected $3$-regular $\mathrm{Tseitin}_2$. Does plain $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ without split-case elimination already refute $3$-regular expander $\mathrm{Tseitin}_2$ in polynomial size, or is width~$3$ strictly required?

\medskip
The companion expanded edition~\cite{Goel2026P4bExpanded} reproduces Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein} verbatim and extends these methods in two further self-contained directions: tree-like arbitrary-real semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ size bounds, universal Boolean-gadget equivalence with essential hyperplane covers, linear variable-nondegenerate real width, disjunctive tree-like $w\text{-}\mathrm{Res}(\mathrm{CP})$ and $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$ trade-offs, and Fibonacci/binary-fiber strips; together with all-modulus $p \ge 2$ Complex Hermitian Sum-of-Squares ($\mathrm{HSOS}$) bounds on $\mathrm{Tseitin}_p$, linear Putinar and Full Schm\"udgen domination barriers, and unbounded-weight full-erasure proof space--download and DAG depth trade-offs.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}